\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,booktabs,array}
\usepackage[textwidth=155mm,textheight=237mm,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Local multipliers and sums of products},pdfauthor={Rongyu Xu},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{example}{Example}
\DeclareMathOperator{\aff}{aff}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\perm}{perm}
\newcommand{\U}{\mathcal U}
\newcommand{\BB}{\mathcal B}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathcal P}
\newcommand{\MM}{\mathcal M}
\newcommand{\eps}{\epsilon}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\ind}[1]{[#1]}
\newcommand{\av}{\mathbb E_{\mu}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\AAf}{\mathbb A}
\newcommand{\GG}{\mathbb G}
\newcommand{\tr}{\mathsf T}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt}
\begin{document}

\begin{center}
{\LARGE\bfseries Local multipliers and sums of products\par}
\medskip
{\large Signed cancellation on every open set\par}
\vspace{6pt}
{\large Rongyu Xu\par}
{\small Johns Hopkins University\quad\texttt{rxu37@jh.edu}\quad ORCID: \href{https://orcid.org/0009-0000-1463-0386}{0009-0000-1463-0386}\par}
\vspace{3pt}
{\small 16 December 2026\quad (CC BY 4.0)\par}
\end{center}

\begin{abstract}
Can one refute a sum of \(m\) parametrized summands by multiplying each
residual coordinate by an arbitrary function of at most \(m-1\) summands
and adding? Over any characteristic-zero field \(K\), for summands given
by a regular map on an irreducible reduced affine variety with Zariski
dense \(K\)-points, we prove that all such local refutations fail on every
nonempty Zariski open subset of the \(m\)-fold parameter space if and only
if the target divided by \(m\) lies in the affine hull of the admissible
single summands. Whenever this holds and a nonempty open set \(\mathcal{U}\) is
prescribed, one finitely supported \(K\)-valued signed measure of mass one
on its \(K\)-points \(\mathcal{U}(K)\) annihilates every finite sum of
zero-constant-term local residual polynomials with read size plus residual
degree at most \(m\), for arbitrarily non-polynomial multipliers. The
proof shifts Grigoriev's Boolean knapsack functional off repeated pools via
truncated Koszul homology and dual rank control. For the \(n\times n\)
permanent, torus scalings of a full-support product strictly separate exact
length (\(\ge 2^{n-1}\)) from all budget-\(m\) local refutations on open
subsets of shorter tables (\(1\le m<2^{n-1}\)).
\end{abstract}

\noindent{\small\textbf{Mathematics Subject Classification (2020):}
68Q17, 68Q15, 14Q20, 03F20.\par}
\smallskip
\noindent{\small\textbf{Keywords:}
arithmetic circuit complexity, Chow rank, permanent, local multipliers,
Nullstellensatz designs, Koszul homology.\par}

\section{Introduction}

Suppose one wishes to prove that a homogeneous polynomial \(P\), such as
the \(n\times n\) permanent, cannot be written as a sum of \(m\)
products of linear forms over a field \(K\) of characteristic zero.
Given a proposed \(m\)-tuple of products, subtract \(P\) from their sum
and collect all coefficient discrepancies into a residual vector \(R\).
Any algebraic recipe that combines the coordinates of \(R\) to produce
the nonzero constant \(1\) immediately certifies that no exact
decomposition of length \(m\) exists in the tested region.

A natural structural question is how much of the candidate decomposition
each term of such a recipe must inspect. Suppose we allow a distinct
multiplier for each occurrence of a residual coordinate, grant it direct
access to the underlying linear factors rather than merely the expanded
products, permit completely unrestricted nonlinear or even
non-polynomial computation over \(K\), and allow each multiplier to
inspect up to \(m-1\) summands, with different terms omitting different
positions. For ordinary products of linear forms, no finite combination
of such local multipliers can ever succeed. On any nonempty Zariski open
set of candidate tables one can exhibit a finite collection of
candidates, \emph{every single one of them wrong}, together with
\(K\)-valued weights of total mass one such that whenever any \(m-1\)
positions are frozen, the weighted residual vectors of the completions
sum to zero coordinate by coordinate. Because a multiplier that reads
only the frozen positions remains constant across that fiber, it factors
out of the inner sum and contributes zero to the total expectation.

\begin{example}[One summand]
Take scalar summands over \(\QQ\) with target \(P=0\), and assign
weights \(2\) and \(-1\) to the two candidate values \(1\) and \(2\).
The weights have total mass \(2-1=1\), while the weighted residual
\(2\cdot 1 - 1\cdot 2 = 0\) vanishes, leaving any multiplier that reads
zero positions powerless.
\end{example}

\begin{example}[Two summands]\label{ex:grid}
Keep \(P=0\), draw the first scalar summand from \(\{1,2\}\), and draw
the second from \(\{3,4\}\). Entrywise multiplication of the residual
matrix by a signed weight matrix produces an alternating checkerboard:
\[
 R=\begin{pmatrix}4&5\\5&6\end{pmatrix},\qquad
 \mu=\begin{pmatrix}15&-12\\-12&10\end{pmatrix},\qquad
 \mu\circ R=60\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
The entries of \(\mu\) sum to one, whereas every row and every column of
\(\mu\circ R\) sums to zero, so arbitrary functions of the first summand
alone or of the second summand alone are annihilated simultaneously.
\end{example}

Example~\ref{ex:grid} might tempt one to start from an alternating sign
matrix and divide entrywise by the residuals, yet two obstructions
appear at once. Vector-valued residuals admit no such scalar division,
and even in one dimension division can force the total mass to vanish:
taking first summands \((0,4)\), second summands \((0,2)\), and target
\(P=3\) yields residual rows \((-3,-1)\) and \((1,3)\), where every
non-trivial matrix annihilating rows and columns after multiplication by
\(R\) has entrywise sum \(1/(-3)-1/(-1)-1/1+1/3=0\).

\paragraph{The collision problem on open sets.}
When repeated summands are permitted in a candidate table, an explicit
multicolor falling-factorial formula suffices. One selects a small
affine basis of image points so that \(P/m\) is an affine combination of
them, pretends each basis element occurs a prescribed (possibly
fractional or negative) number of times in an urn, and applies the
algebraic identities of sampling without replacement. If, however, one
restricts attention to a Zariski open locus---for instance by requiring
all \(m\) summands together with \(P\) to be linearly independent and
each product to have full factor rank---collisions among basis elements
can discard the entire support of the urn formula. The central problem
is therefore whether one can prescribe \emph{any} nonempty Zariski open
set \(\U\subseteq Y^m\) in advance and construct a single finite signed
measure supported entirely inside \(\U(K)\) that preserves all ordered
fiber cancellations.

\paragraph{Overview of main results and proof strategy.}
Theorem~\ref{thm:local} resolves this question completely for any
regular map \(\Phi:Y\to V\) from a nonempty irreducible reduced affine
\(K\)-variety \(Y\) with Zariski dense \(Y(K)\) into a
finite-dimensional \(K\)-vector space \(V\): a single signed measure on
\(\U(K)\) satisfying all ordered \((m-1)\)-fiber equations exists for
every nonempty open \(\U\subseteq Y^m\) if and only if
\(P/m\in\aff_K\Phi(Y(K))\), and this holds if and only if no local
refutation of cost \(|S_\lambda|+d_\lambda\le m\) exists on any such
\(\U\). The support can always be drawn from ordered
\(m\)-tuples of distinct labels in a pool of size \(N=(2m-1)p\), where
\(p=\dim\Span_K\{(1,\Phi(u)):u\in Y(K)\}\).

To move the urn formula off coincident points without losing
cancellation, we introduce \(N\) Boolean selector variables \(z_j\)
subject to \(z_j^2=z_j\). One linear equation in the \(z_j\) prescribes
the selection size \(m\), while \(p-1\) complementary equations
prescribe the target image \(P\). At a pool \(x^\circ\) formed by
repeating \(p\) basis points \(2m-1\) times each, the equations decouple
into \(p\) block sums, where Grigoriev's knapsack functional~\cite{Grigoriev}
provides a Nullstellensatz design separating the constant \(1\) from the
truncated ideal up to degree \(m\). Perturbing the pool into \(\U\) can
in principle increase the rank of the equation matrix and swallow the
constant \(1\). We prevent this by bounding the rank from above through
the syzygies among the equations: at \(x^\circ\), an elementary
\(\mathfrak{sl}_2\) commutator calculation shows that the first homology
of the truncated Boolean Koszul complex vanishes, so every low-degree
relation is generated by pairwise commutations \(f_a f_b - f_b f_a = 0\).
Because commutativity persists for every pool, locking three minors at
\(x^\circ\) traps the equation rank from both sides across a nonempty
Zariski open neighborhood, which meets the intersection of all
\(\fall{N}{m}\) projection pullbacks of \(\U\). Solving a fresh linear
system over \(K\) at one rational pool in this intersection recovers the
design moments, and degree-\((m-1)\) monomial multipliers against the
vector equation extract the ordered table weights without dividing by
fiber masses.

The remaining results delineate the exact scope of this barrier.
Proposition~\ref{prop:short} shows that reducing the block length by one
unit to \(2m-2\) creates a non-trivial first homology group isomorphic
to a direct sum of central raising kernels at resonant target
coordinates, while Proposition~\ref{prop:curve} proves that increasing
the cost budget by one unit to \(m+1\) permits a single-term open-set
refutation at every reading size \(0\le s\le m\). For ordinary products
of linear forms, Proposition~\ref{prop:pure} gives a self-contained
characteristic-zero polarization proof that pure-residual polynomials
vanish through degree \(2m\) (a regime where classical prolongation and
plethysm results in algebraic geometry already force higher degree bounds
for pure polynomial equations on Chow secants), and
Corollary~\ref{cor:ordinary} produces general-position wrong tables for
the permanent. Finally, Theorem~\ref{thm:seed} establishes a strict
methodological separation on a single torus family obtained by scaling
one full-support seed product: a lower-triangular ratio matrix proves
that every exact sum in this family requires at least \(2^{n-1}\)
summands, yet Laurent quadrature places \(\perm_n/m\) in the affine hull
of the normalized family for every \(1\le m<2^{n-1}\), blocking all
local refutations of cost at most \(m\) on the very same family.

\subsection*{Organization of the paper and quick notation guide}

Section~\ref{sec:model} sets up the model, states Theorem~\ref{thm:local}, and
presents the repeated-point calculation. Sections~\ref{sec:boolean}
and~\ref{sec:move} prove truncated Boolean exactness and execute the open-set
perturbation. Section~\ref{sec:short} determines the homology defect at block
size \(2m-2\), and Section~\ref{sec:curve} establishes sharpness at cost
\(m+1\). Section~\ref{sec:chow} treats ordinary products and \(\perm_n\),
Section~\ref{sec:seed} proves the torus separation of Theorem~\ref{thm:seed},
Section~\ref{sec:rational} constructs an explicit rational witness for
\(\perm_3\) at \(m=3\), and Section~\ref{sec:context} situates our results
within algebraic proof complexity, secant geometry, rank barriers, and formal
verification. Table~\ref{tab:p2-notation} collects the recurring symbols used
throughout the paper.

\begin{table}[ht]
\centering
\caption{Quick reference for recurring notation.}\label{tab:p2-notation}
\medskip
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{95mm}@{}}
\toprule
Symbol & Meaning \\
\midrule
\(Y\), \(\Phi:Y\to V\), \(P\in V\) & Irreducible reduced affine \(K\)-variety with dense \(Y(K)\), regular map, and target vector \\
\(R(y)=\sum_{i=1}^m\Phi(y_i)-P\) & Residual vector of an \(m\)-tuple \(y=(y_1,\ldots,y_m)\in Y^m\) \\
\(v(u)=(1,\Phi(u))\), \(W\), \(p\) & Lifted image vector, \(W=\Span_K v(Y(K))\), and \(p=\dim W\) \\
\(\U\subseteq Y^m\), \(y_S\), \(y_{-i}\) & Nonempty Zariski open set, subtuple on \(S\subseteq[m]\), and \((m-1)\)-tuple deleting \(i\) \\
\(\mu\), \(\av f=\sum_y\mu_y f(y)\) & Finitely supported \(K\)-valued signed measure and its expectation \\
\(S_\lambda\), \(d_\lambda\) & Read set and residual degree of a local multiplier term (budget \(|S_\lambda|+d_\lambda\le m\)) \\
\(N=(2m-1)p\), \(\fall{N}{m}\) & Pool size for open-set perturbation and falling factorial \(N(N-1)\cdots(N-m+1)\) \\
\(z_j\), \(f_a\) & Boolean selector variables (\(z_j^2=z_j\)) and affine-constraint equations on a pool \\
\bottomrule
\end{tabular}
\end{table}

\section{Local identities and the affine hull}\label{sec:model}

We retain the parameter of each summand in the candidate data rather
than passing immediately to its image vector, so that a local multiplier
may inspect specific factorizations (and even assign different values to
distinct parameter tuples representing the same vector). Throughout the
paper, \(K\) is a field of characteristic zero, \(V\) is a
finite-dimensional \(K\)-vector space, and \(Y\) is a nonempty
irreducible reduced affine variety over \(K\) whose set \(Y(K)\) of
\(K\)-rational points is Zariski dense; reducedness and irreducibility
mean that the coordinate ring \(\OO=K[Y]\) is an integral domain. Let
\(\Phi:Y\to V\) be a regular map defined over \(K\), fix a target
\(P\in V\) and an integer \(m\ge 1\), and call an ordered \(m\)-tuple
\(y=(y_1,\ldots,y_m)\in Y^m\) a \emph{table} of \(m\) \emph{positions}.
We define the residual map, the lifted map, and its \(K\)-span by
\[
 R(y)=\sum_{i=1}^m\Phi(y_i)-P,\quad
 v(u)=(1,\Phi(u))\in K\oplus V,\quad
 W=\Span_K v(Y(K)),\quad p=\dim W .
\]
For any subset \(S\subseteq[m]=\{1,\ldots,m\}\), write \(y_S\) for the
subtuple of entries at positions in \(S\) listed in increasing index
order, \(y_{-i}\) for the \((m-1)\)-tuple obtained by deleting position
\(i\), and \(\pi_S:Y^m\to Y^{|S|}\) for the canonical projection. By a
\emph{signed measure} on \(Y(K)^m\) we mean a finitely supported
\(K\)-valued function \(\mu\), with expectation
\(\av f=\sum_y\mu_y f(y)\); no ordering, norm, or positivity on \(K\)
is assumed.

Fix a nonempty Zariski open subset \(\U\subseteq Y^m\). A \emph{linear
local refutation} on \(\U(K)\) is a finite identity holding for all
\(y\in\U(K)\) of the form
\begin{equation*}\tag{I}\label{eq:linear}
 1=\sum_\lambda H_\lambda(y_{S_\lambda})[R(y)],
 \qquad |S_\lambda|\le m-1 ,
\end{equation*}
where each \emph{read set} \(S_\lambda\subseteq[m]\) is fixed for that
term and \(H_\lambda:\pi_{S_\lambda}(\U(K))\to V^*\) is an arbitrary
map, not required to be polynomial, rational, or continuous. Linearity
in~\eqref{eq:linear} refers solely to the pairing of \(V^*\) with the
residual vector \(R(y)\); adaptive branching on an unread coordinate is
excluded because testing that coordinate would add its position to
\(S_\lambda\). More generally, we allow nonlinear polynomials in the
residual coordinates weighted by arbitrary functions of \(y_{S_\lambda}\),
assigning \emph{cost} \(|S_\lambda|+d_\lambda\) to a term that reads
\(|S_\lambda|\) positions and has polynomial degree at most \(d_\lambda\)
in \(R(y)\). In the terminology of algebraic proof complexity, each term
acts as a junta-restricted multiplier in the table positions coupled to
bounded residual degree, while the linear functional constructed in
Section~\ref{sec:move} serves as a Nullstellensatz
design~\cite{BIKPRS,BussDesigns}.

\begin{theorem}[Local multiplier barrier]\label{thm:local}
Under the assumptions above, the following four conditions are
equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(P/m\in\aff_K\Phi(Y(K))\).
\item On every nonempty Zariski open \(\U\subseteq Y^m\), there exists a
single signed measure \(\mu\) supported in \(\U(K)\) such that
\begin{equation*}\tag{II}\label{eq:fiber}
 \sum_y\mu_y=1,\qquad
 \sum_{y:\,y_{-i}=\eta}\mu_y R(y)=0
 \quad(i\in[m],\ \eta\in Y(K)^{m-1}).
\end{equation*}
The measure \(\mu\) may be supported on ordered \(m\)-tuples drawn
without label repetition from a pool of \(N=(2m-1)p\) points of
\(Y(K)\), using at most \(\fall{N}{m}\) tables, where
\(\fall{x}{s}=\prod_{j=0}^{s-1}(x-j)\).
\item On every nonempty Zariski open \(\U\subseteq Y^m\), no linear
local refutation~\eqref{eq:linear} exists.
\item On every nonempty Zariski open \(\U\subseteq Y^m\), there is no
finite identity on \(\U(K)\) of the form
\begin{equation*}\tag{III}\label{eq:poly}
 1=\sum_\lambda Q_\lambda(y_{S_\lambda},R(y)),
 \qquad Q_\lambda(x,0)=0,\qquad |S_\lambda|+d_\lambda\le m ,
\end{equation*}
where each \(Q_\lambda(x,r)\) is a polynomial in \(r\in V\) of degree at
most \(d_\lambda\) whose coefficients are arbitrary \(K\)-valued
functions of the local input \(x\in\pi_{S_\lambda}(\U(K))\).
\end{enumerate}
Whenever~\textup{(a)} holds and \(\U\) is given, the single measure of
\textup{(b)} annihilates every individual summand permitted
in~\eqref{eq:linear} or~\eqref{eq:poly}; whenever~\textup{(a)} fails, a
single constant linear functional in \(V^*\) gives a refutation on all
of \(Y(K)^m\) with empty read set and cost one.
\end{theorem}

The quantifier order in Theorem~\ref{thm:local} is essential: \(\U\) may
influence the choice of \(\mu\), whereas \(\mu\) is fixed before any
test functions \(H_\lambda\) or \(Q_\lambda\) are chosen. In~\eqref{eq:poly}
the zero-constant requirement \(Q_\lambda(x,0)=0\) is imposed pointwise
for every \(x\in\pi_{S_\lambda}(\U(K))\), even if no completion of \(x\)
in \(\U(K)\) achieves \(R(y)=0\). Distinct labels in the \(N\)-point
pool need not map to distinct points of \(Y(K)\) unless \(\U\) itself
enforces distinctness, which is permissible whenever \(Y\) has dimension
at least one. Likewise, whenever the open locus \(\{y\in Y^m:R(y)\ne 0\}\)
is nonempty, intersecting \(\U\) with it ensures that every table in the
support of \(\mu\) is genuinely wrong; the degenerate case of a constant
map \(\Phi\equiv P/m\) explains why nonemptiness of \(R\ne 0\) must be
checked rather than assumed.

\begin{lemma}[Affine hull]\label{lem:aff}
Set \(b=(m,P)\in K\oplus V\). Condition~\textup{(a)} of
Theorem~\ref{thm:local} is equivalent to \(b\in W\), and replacing
\(\Phi(Y(K))\) by the geometric image of \(\Phi\) or its Zariski closure
yields the same affine hull condition on \(P/m\). The existence of even
one signed measure on \(Y(K)^m\) satisfying~\eqref{eq:fiber}
implies~\textup{(a)}.
\end{lemma}

\begin{proof}
Writing \(b=\sum_a c_a v(u_a)\) with \(u_a\in Y(K)\) forces
\(\sum_a c_a=m\) in the first coordinate, so dividing by \(m\) expresses
\(P/m\) as an affine combination of the \(\Phi(u_a)\), and multiplying
by \(m\) reverses the step. Because \(Y\) is reduced and \(Y(K)\) is
Zariski dense, any \(K\)-linear functional on \(K\oplus V\) vanishing on
\(W\) pulls back to the zero regular function on \(Y\). Extending a
basis of \(W\) to \(K\oplus V\) therefore supplies linear defining
equations of \(W\) that vanish on the entire geometric image of \(v\)
and on its closure, while the spanning points \(v(u_a)\) already lie in
\(v(Y(K))\); this identifies the affine hulls over \(K\) without
requiring geometric image points to admit \(K\)-rational preimages.

Conversely, summing the fiber identity in~\eqref{eq:fiber} over all
\(\eta\in Y(K)^{m-1}\) for a fixed \(i\) shows that
\(\sum_y\mu_y(\sum_{j=1}^m\Phi(y_j)-P)=0\); since \(\sum_y\mu_y=1\),
assigning weight \(\mu_y/m\) to each \(\Phi(y_j)\) exhibits \(P/m\) in
\(\aff_K\Phi(Y(K))\). Finally, if \(b\notin W\), we may pick a linear
functional \(\ell=(a,L)\in(K\oplus V)^*\) vanishing on \(W\) with
\(\ell(b)=-1\), whereupon
\(L(R(y))=\ell(\sum_{j=1}^m v(y_j)-b)=-\ell(b)=1\) for all
\(y\in Y(K)^m\).
\end{proof}

To see why the first coordinate of \(b=(m,P)\) cannot be projected out
prematurely, take \(\Phi(t)=(t,1)\) on \(\AAf^1\), \(m=2\), and
\(P=(0,3)\). Here \(R_2(y)=1+1-3=-1\) everywhere, giving an immediate
constant refutation \(-R_2(y)=1\) because \((2,0,3)\notin W\).

\subsection{The calculation when repetitions are allowed}

Assume from now on that \(b\in W\). By successive selection we choose
\(p\) actual rational points \(u_1,\ldots,u_p\in Y(K)\) whose lifts
\(v_a=v(u_a)\) form a basis of \(W\), and expand \(b=\sum_{a=1}^p c_a v_a\)
with \(\sum_{a=1}^p c_a=m\). Color each of the \(m\) table positions by
an index \(a\in[p]\), place \(u_a\) in every position of color \(a\),
and assign to any coloring with color multiplicities \((r_1,\ldots,r_p)\)
the weight
\[
 \frac{1}{m!}\prod_{a=1}^p\fall{c_a}{r_a}.
\]
For any partial coloring of \(k<m\) positions whose partial product of
falling factorials is \(\Pi_k\), appending color \(a\) multiplies the
numerator by \(c_a-r_a\), and summing over \(a\in[p]\) yields
\(\sum_a(c_a-r_a)\Pi_k=(m-k)\Pi_k\). Induction from \(k=0\) gives total
mass one. At \(k=m-1\), the factors \(c_a-r_a\) sum to one and satisfy
\[
 \sum_{a=1}^p(c_a-r_a)\Phi(u_a)=P-\sum_{a=1}^p r_a\Phi(u_a),
\]
which establishes~\eqref{eq:fiber} on \(Y(K)^m\) even when \(\Pi_{m-1}=0\).
Nevertheless, for \(\Phi(t)=t\) on \(\AAf^1\) with \(p=2\) and \(m=3\),
every \(3\)-coloring repeats at least one of the two basis points, so
removing tables with repeated entries destroys the entire support.

\begin{example}[Why separate bases per position can fail]
Replacing a single shared basis by distinct affine bases in different
positions still need not admit compatible weights. Take \(m=2\),
\(\Phi\) the identity on \(\AAf^2\), and \(P=(0,0)\), with first-position
basis \(u=((0,0),(1,0),(0,1))\) and second-position basis
\(w=((2,0),(0,3),(1,1))\). Expressing \(-u_a\) in the affine basis \(w\)
along rows and \(-w_b\) in the affine basis \(u\) along columns gives
\[
 \alpha=\begin{pmatrix}-3&-2&6\\-5&-3&9\\-4&-3&8\end{pmatrix},
 \qquad
 \beta=\begin{pmatrix}3&4&3\\-2&0&-1\\0&-3&-1\end{pmatrix}.
\]
Because \(u\) and \(w\) are affine bases, fiber cancellation along rows
and columns forces the row sums \(s_a\) and column sums \(t_b\) of any
annihilating weight matrix \(\mu_{ab}\) to satisfy
\(\mu_{ab}=s_a\alpha_{ab}=t_b\beta_{ab}\), even without normalizing the
total mass. At \((a,b)=(3,1)\) one gets \(-4s_3=0\), hence \(s_3=0\);
row three then forces \(t_2=t_3=0\), and column three forces
\(s_1=s_2=0\), leaving only \(\mu=0\). Our pool construction overcomes
this rigidity by using more labels than basis vectors.
\end{example}

\section{Relations at a pool of repeated points}\label{sec:boolean}

To deform the repeated-point construction into a prescribed open set, we
encode subset selection inside a commutative Boolean algebra whose
defining linear forms vary regularly with the pool points. The degree
truncation below restricts only the auxiliary label monomials used to
build the measure; it imposes no restriction whatsoever on the algebraic
or analytic complexity of the local multipliers in~\eqref{eq:linear}
and~\eqref{eq:poly}.

\subsection{Boolean selection}

Set \(M=2m-1\) and \(N=Mp\), partition \([N]\) into \(p\) consecutive
blocks \(B_1,\ldots,B_p\) of size \(M\), and write
\(x=(x_1,\ldots,x_N)\in Y^N\) for an ordered pool of \(N\) points. Let
\(\phi_1,\ldots,\phi_p\in(K\oplus V)^*\) extend the dual basis of
\(v_1,\ldots,v_p\in W\) linearly to \(K\oplus V\). Inside the Boolean
quotient algebra
\[
 \BB=K[z_1,\ldots,z_N]/(z_j^2-z_j: j\in[N]),
\]
put \(z_S=\prod_{j\in S}z_j\) with \(z_\varnothing=1\), and associate to
each basis coordinate \(a\in[p]\) the inhomogeneous linear element
\[
 f_a(x,z)=\sum_{j=1}^N \phi_a(v(x_j))z_j-c_a .
\]
Because \(v(x_j)\in W\) for every \(x_j\in Y\) by Lemma~\ref{lem:aff},
summing against the basis \(v_a\) recovers the full lifted residual and,
in its initial coordinate, the selection count:
\begin{equation}\label{eq:lift}
 \sum_{a=1}^p v_a f_a(x,z)=\sum_{j=1}^N z_j v(x_j)-b,\qquad
 \sum_{a=1}^p f_a(x,z)=\sum_{j=1}^N z_j-m .
\end{equation}
Idempotence \(z_j^2=z_j\) ensures that the squarefree monomials \(z_S\)
(\(S\subseteq[N]\)) span \(\BB\), and evaluating them at indicator
vectors \(\mathbf1_T\in\{0,1\}^N\) gives \(z_S(\mathbf1_T)=\ind{S\subseteq T}\),
which forms an upper-triangular matrix with unit diagonal when subsets
are ordered by nondecreasing cardinality; hence the \(2^N\) squarefree
monomials form a \(K\)-basis of \(\BB\).

Denote by \(F_s\subseteq\BB\) the subspace spanned by all \(z_S\) with
\(|S|\le s\) (setting \(F_s=0\) for \(s<0\)), let \(E=K^p\) have standard
basis \(\eps_1,\ldots,\eps_p\), and consider the truncated three-term
Koszul sequence
\begin{equation}\label{eq:complex}
 F_{m-2}\otimes\bigwedge^2 E
 \xrightarrow{d_2(x)} F_{m-1}\otimes E
 \xrightarrow{d_1(x)} F_m ,
\end{equation}
with \(K\)-linear differentials defined by
\[
 d_2(x)(h\otimes\eps_a\wedge\eps_b)=h f_a\otimes\eps_b-h f_b\otimes\eps_a,
 \qquad
 d_1(x)\left(\sum_{a=1}^p g_a\otimes\eps_a\right)=\sum_{a=1}^p g_a f_a .
\]
Multiplying by \(f_a\) raises Boolean degree by at most one, and
commutativity of \(\BB\) gives
\(d_1(x)(d_2(x)(h\otimes\eps_a\wedge\eps_b))=h(f_a f_b-f_b f_a)=0\) for
every pool \(x\in Y^N\). At the repeated reference pool \(x^\circ\)
defined by \(x_j^\circ=u_a\) for all \(j\in B_a\), duality
\(\phi_b(v(u_a))=\ind{a=b}\) decouples the equations into disjoint block
sums
\[
 f_a(x^\circ,z)=e_a-c_a,\qquad e_a=\sum_{j\in B_a}z_j .
\]
Samples drawn from \(x^\circ\) need not lie in \(\U\). By contrast, if
\(b\notin W\) one must retain the full ambient lifted equations outside
\(W\), causing \(1\) to enter \(\im d_1\): in the negative example
\(\Phi(t)=(t,1)\), \(m=2\), \(P=(0,3)\) at the six-point pool
\((0,1,2,3,4,5)\), the ambient space has three lifted equations
(\(\sum_j z_j-2\), \(\sum_j j z_j\), and \(\sum_j z_j-3\), acting on
\(F_1\otimes K^3\) of dimension \(21\)); subtracting the third from the
first gives \((\sum_j z_j-2)-(\sum_j z_j-3)=1\), and both \(d_1\) and
\([d_1\mid\mathbf1]\) have rank \(18\).

\begin{lemma}[Truncated Boolean exactness]\label{lem:exact}
At the repeated pool \(x^\circ\), the sequence~\eqref{eq:complex} is
exact at \(F_{m-1}\otimes E\) for all constants \(c_1,\ldots,c_p\in K\).
\end{lemma}

\begin{proof}
We pass to the associated graded algebra of the filtration \(\{F_s\}\),
establish exactness one block at a time, and peel off top-degree terms
in \(\BB\) iteratively.

\paragraph{Associated graded factorization.}
In \(\BB\), the product \(z_S z_T = z_{S\cup T}\) has degree strictly
less than \(|S|+|T|\) precisely when \(S\cap T\ne\varnothing\). The
associated graded algebra of \(\BB\) is therefore the exterior-like
commutative square-zero tensor product
\[
 A=\bigotimes_{a=1}^p A_a,\qquad
 A_a=K[z_j:j\in B_a]/(z_j^2:j\in B_a),
\]
whose basis again consists of squarefree monomials. Write \(A_{a,r}\)
for the homogeneous component of degree \(r\) in block \(a\) and \(A_r\)
for total degree \(r\) in \(A\), with negative degrees zero.

\paragraph{Injectivity on one block.}
Within a fixed block \(B_a\) of size \(M\), let \(U\) denote
multiplication by \(e_a\) in \(A_a\) and define the lowering operator
\(D z_S=\sum_{j\in S}z_{S\setminus\{j\}}\). Full rank of adjacent subset
incidence maps and the hard Lefschetz property of \(A_a\) are classical
\cite{Gottlieb,Stanley}; ten lines verify injectivity directly over any
characteristic-zero field \(K\) without choosing an inner product. On
\(A_{a,r}\), swapping an added label with a deleted label occurs equally
often in \(DU\) and \(UD\), while adding and deleting the same label
occurs \(M-r\) times in \(DU\) and \(r\) times in \(UD\), yielding
\begin{equation}\label{eq:commute}
 DU-UD=(M-2r)I .
\end{equation}
If \(Ux=0\) for some \(x\in A_{a,r}\), commuting \(U\) past \(h\) copies
of \(D\) by induction on \(h\) gives
\begin{equation}\label{eq:lower}
 UD^h x=-h(M-2r+h-1)D^{h-1}x\qquad(1\le h\le r+1),
\end{equation}
since the base case \(h=1\) is~\eqref{eq:commute} and advancing from
\(h\) to \(h+1\) adds \(M-2(r-h)=M-2r+2h\) to the bracketed integer
\(h(M-2r+h-1)\), producing \((h+1)(M-2r+h)\). When \(r<M/2\), every
scalar \(-h(M-2r+h-1)\) for \(1\le h\le r+1\) is a negative integer,
hence invertible in \(K\). Because \(D^{r+1}x\in A_{a,-1}=0\), reading
\eqref{eq:lower} downward from \(h=r+1\) to \(h=1\) forces \(x=0\). With
\(M=2m-1\), multiplication \(U_a:A_{a,r}\to A_{a,r+1}\) is therefore
injective for all \(r\le m-1\).

\paragraph{Graded Koszul homology.}
Assign internal degree \(r+h\) to \(A_r\otimes\bigwedge^h E\). The
graded Koszul differential
\[
 \partial_h(x\otimes\eps_{a_1}\wedge\cdots\wedge\eps_{a_h})
 =\sum_{j=1}^h(-1)^{j-1}e_{a_j}x\otimes
 \eps_{a_1}\wedge\cdots\wedge\widehat{\eps_{a_j}}
 \wedge\cdots\wedge\eps_{a_h}
\]
preserves internal degree and satisfies \(\partial_{h-1}\partial_h=0\).
For each block \(a\in[p]\) and internal degree \(k_a\ge 0\), form the
two-term complex \(C^a(k_a)\) concentrated in homological degrees \(1\)
and \(0\):
\[
 0\longrightarrow A_{a,k_a-1}\eps_a
 \xrightarrow{U_a}A_{a,k_a}\longrightarrow 0 .
\]
Writing each squarefree monomial as a product of block factors and
ordering exterior basis wedges with \(a_1<\cdots<a_h\) identifies the
internal-degree-\(k\) slice of \((A\otimes\bigwedge^\bullet E,\partial)\)
with the direct sum over \(k_1+\cdots+k_p=k\) of the tensor products
\(\bigotimes_{a=1}^p C^a(k_a)\): acting on block \(a\) skips precisely
the \(h_b\in\{0,1\}\) wedge factors with \(b<a\), matching the Koszul
sign \((-1)^{\sum_{b<a}h_b}\).

Over the field \(K\), the K\"unneth decomposition in internal degree
\(k\) takes the form
\begin{equation}\label{eq:kunneth}
 H_h(K_\bullet(e;A))_k \simeq
 \bigoplus_{\substack{\sum_a k_a=k\\\sum_a h_a=h}}
 \bigotimes_{a=1}^p H_{h_a}(C^a)_{k_a}.
\end{equation}
Explicitly, splitting each \(C^a(k_a)\) into a zero-differential
homology complement \(L^a\) and an isomorphic boundary pair joined by a
chain contraction \(s_a\) (\(\partial_a s_a + s_a\partial_a = I\)) gives
a signed contraction on every tensor summand containing at least one
boundary pair, because cross-terms acting on distinct blocks anticommute
and cancel. At homological degree \(h=1\), any nonzero tensor summand
in~\eqref{eq:kunneth} has \(h_a=1\) for a single block \(a\) and
\(h_b=0\) for all \(b\ne a\), with every \(k_b\ge 0\). Whenever
\(k\le m\), the active block satisfies \(k_a\le m\), so its degree-\(1\)
source \(A_{a,k_a-1}\) either vanishes (if \(k_a=0\)) or has degree
\(k_a-1\le m-1\), where \(U_a\) is injective. Thus
\(H_1(K_\bullet(e;A))_k=0\) for all \(k\le m\).

\paragraph{Lifting back to the Boolean filtration.}
Let \(g\in F_{m-1}\otimes E\) satisfy \(d_1(x^\circ)g=0\), and let
\(r\le m-1\) be the smallest nonnegative integer with \(g\in F_r\otimes E\). In
\(F_{r+1}/F_r\simeq A_{r+1}\), both the constant shifts \(-c_a\) and all
Boolean products \(z_j z_S\) with \(j\in S\) drop into \(F_r\), so the
class \(\bar g\in A_r\otimes E\) of \(g\) satisfies \(\partial_1\bar g=0\)
at internal degree \(r+1\le m\). If \(r=0\), vanishing of \(H_1\) at
internal degree \(1\) gives \(\bar g\in\im\partial_2=0\), hence \(g=0\).
If \(r\ge 1\), exactness supplies \(\bar h\in A_{r-1}\otimes\bigwedge^2 E\)
with \(\partial_2\bar h=\bar g\). Lifting \(\bar h\) via the squarefree
monomial basis to \(h\in F_{r-1}\otimes\bigwedge^2 E\) makes
\(g-d_2(x^\circ)h\) a cycle in \(F_{r-1}\otimes E\); induction on \(r\)
concludes that \(g\in\im d_2(x^\circ)\), covering the degenerate cases
\(m=1\) and \(p=1\) without change.
\end{proof}

\subsection{Separating the constant}

Exactness at the middle term fixes \(\rk d_1(x^\circ)\) once
\(\rk d_2(x^\circ)\) is known, and we next verify that the constant
\(1\) lies outside \(\im d_1(x^\circ)\) by exhibiting an explicit
separating functional.

\begin{lemma}[Block moments]\label{lem:block}
At \(x^\circ\) there exists a \(K\)-linear functional
\(\Lambda^\circ:F_m\to K\) satisfying \(\Lambda^\circ(1)=1\) and
\(\Lambda^\circ\circ d_1(x^\circ)=0\).
\end{lemma}

\begin{proof}
Following Grigoriev's Boolean knapsack functional
\cite[Lemma~1.3 and the preceding formula]{Grigoriev} on each block, set
\[
 L_a(s)=\frac{\fall{c_a}{s}}{\fall{M}{s}}\quad(0\le s\le M),
 \qquad
 \Lambda^\circ(z_S)=\prod_{a=1}^p L_a(|S\cap B_a|)\quad(|S|\le m).
\]
Because \(M=2m-1\ge m\), every denominator \(\fall{M}{s}\) for
\(0\le s\le m\) is a positive integer, hence nonzero in \(K\), and
\(L_a(0)=1\) gives \(\Lambda^\circ(1)=1\). Factoring out the last factor
of numerator and denominator yields the polynomial identity
\[
 (M-s)L_a(s+1)=(c_a-s)L_a(s)\qquad(0\le s\le m-1)
\]
for every \(c_a\in K\) (when \(c_a\in\{0,\ldots,m-1\}\), both sides
vanish automatically from \(s=c_a\) onward). For any \(S\subseteq[N]\)
with \(|S|\le m-1\) and \(s=|S\cap B_a|\), Boolean multiplication gives
\[
 (e_a-c_a)z_S=(s-c_a)z_S+\sum_{j\in B_a\setminus S}z_{S\cup\{j\}},
\]
since \(z_j z_S=z_S\) for the \(s\) indices \(j\in S\cap B_a\). Applying
\(\Lambda^\circ\) factors out \(\prod_{b\ne a}L_b(|S\cap B_b|)\) and
leaves \(((s-c_a)L_a(s)+(M-s)L_a(s+1))=0\), so
\(\Lambda^\circ(z_S f_a(x^\circ,z))=0\).
\end{proof}

In algebraic proof complexity, a linear functional on the truncated
monomial space annihilating low-degree multiples of the axioms while
sending \(1\) to \(1\) is a \emph{Nullstellensatz design}
\cite{BIKPRS,BussDesigns}. Note that stripping top-degree terms as in
the last paragraph of the proof of Lemma~\ref{lem:exact} already shows
directly that \(d_1(x^\circ)g=1\) has no solution \(g\in F_{m-1}\otimes E\);
the explicit formula for \(\Lambda^\circ\) makes transparent how
hypergeometric sampling moments arise at the repeated pool.

\section{Moving the pool and recovering the weights}\label{sec:move}

The block-product functional \(\Lambda^\circ\) itself is tied to the
repeated pool \(x^\circ\), where many ordered \(m\)-tuples collide or
fall outside \(\U\). Rather than transporting the weights formulaically,
we transport only the equality of two complementary matrix ranks to a
rational pool inside the open target region and solve a new finite
linear system over \(K\) there.

\begin{lemma}[Simultaneous choice of parameters]\label{lem:open}
There exist a rational pool \(x^*\in Y(K)^N\) such that every ordered
\(m\)-tuple of distinct labels from \(x^*\) belongs to \(\U(K)\), and a
\(K\)-linear functional \(\Lambda:F_m\to K\) satisfying \(\Lambda(1)=1\)
and \(\Lambda\circ d_1(x^*)=0\).
\end{lemma}

\begin{proof}
Let \(d_{\mathrm{mid}}=\dim(F_{m-1}\otimes E)=p\dim F_{m-1}\) and put
\(r_i=\rk d_i(x^\circ)\) for \(i=1,2\). Lemmas~\ref{lem:exact}
and~\ref{lem:block} yield
\[
 r_1+r_2=d_{\mathrm{mid}},\qquad
 \rk[d_1(x^\circ)\mid\mathbf1]=r_1+1 ,
\]
where \(\mathbf1\in F_m\) is the column vector of the constant monomial
\(1\). With respect to the squarefree monomial bases, the matrices of
\(d_1(x)\), \(d_2(x)\), and \([d_1(x)\mid\mathbf1]\) have regular entries
in \(\OO^{\otimes N}\). Choose determinants of sizes \(r_1\), \(r_2\),
and \(r_1+1\) in these three matrices that are nonzero at \(x^\circ\)
(taking the \(0\times 0\) determinant to be \(1\)). On the principal
open locus \(\mathcal W_1\subseteq Y^N\) where the product of these
three minors does not vanish, the identity \(d_1(x)d_2(x)=0\) traps
\(\rk d_1(x)\) from both sides:
\begin{equation}\label{eq:ranks}
 r_1\le\rk d_1(x)\le d_{\mathrm{mid}}-\rk d_2(x)
    \le d_{\mathrm{mid}}-r_2=r_1 .
\end{equation}
Thus \(\rk d_1(x)=r_1\) and \(\rk[d_1(x)\mid\mathbf1]=r_1+1\) across all
of \(\mathcal W_1\). Controlling \(\rk d_2(x)\) is indispensable here:
preserving an augmented minor of size \(r_1+1\) alone would not stop
\(d_1(x)\) itself from gaining rank and absorbing \(\mathbf1\).

In characteristic zero, an irreducible reduced variety \(Y\) with
Zariski dense \(Y(K)\) is automatically geometrically irreducible, so
\(Y^N\) is irreducible with dense \(K\)-points; we write out the short
inductive point-selection step directly over \(K\). Because \(\OO=K[Y]\)
is a domain and \(Y(K)\) is dense, any finite list of nonzero elements
of \(\OO\) is simultaneously nonzero at some point of \(Y(K)\). The same
holds for finitely many nonzero elements of \(L\otimes_K\OO\) for any
field extension \(L/K\), by expanding each element in a finite
\(K\)-linearly independent subset of \(L\) and avoiding the zeros of one
nonzero \(\OO\)-coefficient per element. By induction on \(N\), given
finitely many nonzero elements of \(L\otimes_K\OO^{\otimes N}\), expand
each in a \(K\)-basis of the last factor \(\OO\), retain one nonzero
coefficient in \(L\otimes_K\OO^{\otimes(N-1)}\) per element, evaluate
the first \(N-1\) factors at a common point of \(Y(K)^{N-1}\) where all
retained coefficients are nonzero, and finally choose the \(N\)-th point
in \(Y(K)\) outside the zeros of the resulting nonzero functions in
\(L\otimes_K\OO\). Since every nonempty Zariski open subset of \(Y^N\) (even if
initially defined over an extension of \(K\)) contains a nonempty
principal open set defined over an extension \(L/K\), any finite family
of nonempty open subsets of \(Y^N\) meets \(Y(K)^N\).

For each ordered injection \(\iota:[m]\hookrightarrow[N]\), let
\(\pi_\iota:Y^N\to Y^m\) extract the entries
\((x_{\iota(1)},\ldots,x_{\iota(m)})\). Because \(N=(2m-1)p\ge m\) and
\(Y(K)\) is nonempty, \(\pi_\iota\) admits a right section filling the
\(N-m\) unused coordinates with a fixed point of \(Y(K)\), so
\(\pi_\iota^{-1}(\U)\) is nonempty even when \(\U\) lacks permutation
symmetry. Applying the preceding density step to the \(\fall{N}{m}+1\)
nonempty open sets in
\[
 \mathcal W_1\cap\bigcap_{\iota:[m]\hookrightarrow[N]}
                 \pi_\iota^{-1}(\U)
\]
produces a single rational pool \(x^*\in Y(K)^N\) inside the
intersection. At \(x^*\), Equation~\eqref{eq:ranks} shows that
\(\mathbf1\notin\im d_1(x^*)\) inside the \(K\)-vector space \(F_m\);
adjoining \(\mathbf1\) to a column basis of \(d_1(x^*)\), extending to a
basis of \(F_m\) over \(K\), and reading the dual coordinate of
\(\mathbf1\) yields \(\Lambda:F_m\to K\) with \(\Lambda(1)=1\) and
\(\Lambda\circ d_1(x^*)=0\).
\end{proof}

\begin{lemma}[From moments to ordered tables]\label{lem:weights}
The rational pool \(x^*\) and design functional \(\Lambda\) of
Lemma~\ref{lem:open} induce a signed measure \(\mu\) supported in
\(\U(K)\) on at most \(\fall{N}{m}\) tables and satisfying~\eqref{eq:fiber}.
\end{lemma}

\begin{proof}
Put \(L_T=\Lambda(z_T)\) for \(|T|\le m\) and \(F_j^*=\Phi(x_j^*)\) for
\(j\in[N]\). Multiplying the count identity in~\eqref{eq:lift} by
\(z_T\) for \(|T|\le m-1\) produces an element of \(\im d_1(x^*)\);
since \(z_j z_T=z_T\) for the \(|T|\) indices \(j\in T\), applying
\(\Lambda\) yields the moment recurrence
\begin{equation}\label{eq:moment}
 \sum_{j\notin T}L_{T\cup\{j\}}=(m-|T|)L_T\qquad(|T|\le m-1).
\end{equation}
Notice that \(\sum_j z_j-m\) vanishes only under \(\Lambda\), not in
\(\BB\) itself. Setting \(\Sigma_r=\sum_{|T|=r}L_T\), each
\((r+1)\)-element subset is counted \(r+1\) times on the left of
\eqref{eq:moment}, so
\[
 (r+1)\Sigma_{r+1}=(m-r)\Sigma_r\quad(0\le r\le m-1),\qquad
 \Sigma_0=L_\varnothing=1,\qquad
 \Sigma_r=\binom{m}{r}\quad(0\le r\le m).
\]
In particular, the top-tier weights \(w_S=L_S\) (\(|S|=m\)) satisfy
\(\sum_{|S|=m}w_S=\Sigma_m=1\). Next, for any \((m-1)\)-subset \(T\),
multiplying the lifted vector identity in~\eqref{eq:lift} by \(z_T\) and
applying \(\Lambda\) coordinatewise gives
\[
 0=L_T\left(\sum_{k\in T}v(x_k^*)-b\right)
    +\sum_{j\notin T}w_{T\cup\{j\}}v(x_j^*).
\]
Substituting \(L_T=\sum_{j\notin T}w_{T\cup\{j\}}\) from~\eqref{eq:moment}
at \(|T|=m-1\) and projecting to \(V\) yields
\begin{equation}\label{eq:completion}
 \sum_{j\notin T}w_{T\cup\{j\}}
 \left(F_j^*+\sum_{k\in T}F_k^*-P\right)=0
\end{equation}
without dividing by \(L_T\), so fibers with \(L_T=0\) satisfy the same
vector cancellation.

Now assign weight \(w_S/m!\) to each of the \(m!\) bijections
\(\iota:[m]\to S\), push this weight forward along
\(\iota\mapsto\pi_\iota(x^*)\in\U(K)\), and sum weights whenever
distinct label sequences map to the same table in \(Y(K)^m\). Total mass
remains \(\sum_{|S|=m}m!(w_S/m!)=1\), and at most \(\fall{N}{m}\) tables
receive nonzero weight. Fix a position \(i\in[m]\) and a fiber tuple
\(\eta\in Y(K)^{m-1}\). Partition the ordered injections \(\iota\) with
\(\pi_\iota(x^*)_{-i}=\eta\) according to the ordered \((m-1)\)-tuple of
distinct labels occupying positions \([m]\setminus\{i\}\). For each such
ordered \((m-1)\)-tuple with underlying \((m-1)\)-set \(T\), the label
\(\iota(i)=j\) ranges freely over \([N]\setminus T\), contributing
\(1/m!\) times~\eqref{eq:completion}, which vanishes identically
(including when no ordered label list maps to \(\eta\), or when \(m=1\)
and \(T=\varnothing\)).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Lemmas~\ref{lem:aff}, \ref{lem:open}, and~\ref{lem:weights} establish
\(\textup{(a)}\Leftrightarrow\textup{(b)}\). Assume~\textup{(b)} for a
given nonempty open \(\U\subseteq Y^m\), and let \(\mu\) be the
resulting measure on \(\U(K)\). For any single term
\(H_\lambda(y_{S_\lambda})[R(y)]\) in~\eqref{eq:linear}, pick an omitted
position \(i\in[m]\setminus S_\lambda\); grouping the finite sum
\(\av(H_\lambda(y_{S_\lambda})[R(y)])\) by \(\eta=y_{-i}\) factors the
constant functional \(H_\lambda(y_{S_\lambda})\) outside the inner fiber
sum of~\eqref{eq:fiber}, giving zero.

To see that \(\mu\) also annihilates every allowed term
\(Q_\lambda(y_{S_\lambda},R(y))\) in~\eqref{eq:poly}, choose a dual basis
\(\ell_1,\ldots,\ell_{\dim V}\) of \(V^*\). Because \(Q_\lambda(x,0)=0\),
expanding \(Q_\lambda\) as a polynomial in the residual coordinates
writes it as a finite sum of products of the form
\[
 h(y_S)\ell_{a_1}(R(y))\cdots\ell_{a_k}(R(y)),
 \qquad 1\le k\le d_\lambda,\qquad |S|+k\le m .
\]
Leave the final factor \(\ell_{a_k}(R(y))\) intact, and in each of the
first \(k-1\) factors substitute
\(\ell_{a_r}(R(y))=\sum_{j=1}^m\ell_{a_r}(\Phi(y_j))-\ell_{a_r}(P)\) and
distribute the product completely. Every resulting summand has the form
\(\widetilde h(y_{S'})[\ell_{a_k}(R(y))]\) where \(S'\) adjoins at most
\(k-1\) indices to \(S\), so \(|S'|\le |S|+k-1\le m-1\). Thus the
pointwise functions permitted on the right-hand sides
of~\eqref{eq:linear} and~\eqref{eq:poly} have the exact same \(K\)-linear
span on \(\U(K)\). Since \(\av(1)=1\) while \(\av\) vanishes on this
entire span, neither~\eqref{eq:linear} nor~\eqref{eq:poly} can hold,
proving \(\textup{(b)}\Rightarrow\textup{(d)}\Rightarrow\textup{(c)}\).
Finally, if~\textup{(a)} fails, the proof of Lemma~\ref{lem:aff} supplies a single
constant functional \(L\in V^*\) with \(L(R(y))=1\) on all of
\(Y(K)^m\), hence on \(\U(K)\) for every nonempty open \(\U\), proving
\(\textup{(c)}\Rightarrow\textup{(a)}\).
\end{proof}

Because \(\mu\) has finite support, the impossibility of~\eqref{eq:linear}
and~\eqref{eq:poly} extends immediately to infinite formal sums in which
only finitely many terms are nonzero at each table of \(\U(K)\), with no
topology or convergence required on \(K\).

\section{Sharpness of the block length}\label{sec:short}

Block size \(M=2m-1\) in Lemma~\ref{lem:exact} is the smallest uniform
choice for which multiplication by \(e_a\) on \(A_a\) is injective
through degree \(m-1\). Dropping by one label per block to \(M=2m-2\)
already introduces a central kernel in the associated graded algebra;
whether a graded kernel vector survives to the actual filtered Boolean
complex depends on an arithmetic resonance with the target coordinate
\(c_a\).

\begin{proposition}[Short blocks]\label{prop:short}
Let \(m\ge 2\), set \(r=m-1\), and take uniform block size \(M=2r\) at
the repeated pool \(x^\circ\) with \(N=Mp\). Denote by
\(E_a=\ker(U_a:A_{a,r}\to A_{a,r+1})\) the central raising kernel in
block \(a\). For the truncated Boolean sequence~\eqref{eq:complex} with
\(f_a=e_a-c_a\), there is a \(K\)-linear isomorphism
\begin{equation}\label{eq:short}
 \ker d_1(x^\circ)/\im d_2(x^\circ) \simeq
 \bigoplus_{a:\,c_a=r}E_a\eps_a,\qquad
 \dim E_a=\binom{2r}{r}-\binom{2r}{r+1}.
\end{equation}
\end{proposition}

\begin{proof}
In the canonical monomial bases of \(A_a\), the transpose of
\(U_a:A_{a,r}\to A_{a,r+1}\) is the lowering operator from degree
\(r+1\) to degree \(r\), which subset complementation inside \(B_a\)
identifies with \(U_a:A_{a,r-1}\to A_{a,r}\). Because \(r-1<M/2=r\),
Equation~\eqref{eq:lower} shows that \(U_a\) is injective on
\(A_{a,r-1}\), so \(U_a:A_{a,r}\to A_{a,r+1}\) is surjective and
\(\dim E_a=\binom{2r}{r}-\binom{2r}{r+1}>0\).

By~\eqref{eq:kunneth}, \(H_1(K_\bullet(e;A))_k=0\) for all \(k<m\), while
at internal degree \(k=m=r+1\) a nonzero summand must place homological
degree \(1\) and internal degree \(r+1\) in a single block \(a\) and
internal degree \(0\) in all remaining blocks, contributing
\(\bigoplus_{a=1}^p E_a\eps_a\). Subtracting lifted boundaries from top
degrees downward as in Lemma~\ref{lem:exact} reduces any cycle in
\(\ker d_1(x^\circ)\) modulo \(\im d_2(x^\circ)\) to the form
\[
 \sum_{a=1}^p x_a\otimes\eps_a + g,\qquad
 x_a\in E_a,\quad g\in F_{r-1}\otimes E ,
\]
where we identify \(E_a\subseteq A_{a,r}\) with the subspace of pure
block-\(a\) squarefree polynomials of degree \(r\) in \(F_r\). In
\(\BB\), multiplying a degree-\(r\) pure block-\(a\) word by \(e_a\)
produces \(U_a x_a=0\) on new labels and \(r x_a\) from the \(r\)
repeated labels, so \(e_a x_a = r x_a\) identically in \(\BB\).
Projecting \(0=d_1(x^\circ)(\sum_a x_a\otimes\eps_a + g)\) onto the
span of pure block-\(a\) words of degree \(r\) eliminates all cross-block
terms and constants from \(b\ne a\), leaving only \((r-c_a)x_a\) plus
a possible top-degree contribution from \(g_a\), which lies in
\(U_a(A_{a,r-1})\). Thus \((r-c_a)x_a\in U_a(A_{a,r-1})\).

We verify that \(E_a\cap U_a(A_{a,r-1})=0\). Dropping the subscript
\(a\), any \(x\in E_a\) lies in degree \(r=M/2\), where~\eqref{eq:commute}
gives \(DU-UD=0\); hence \(U(Dx)=D(Ux)=0\), and injectivity of \(U\) on
degree \(r-1\) forces \(Dx=0\). If \(x=Uy\) with \(y\in A_{a,r-1}\),
then \(DUy=Dx=0\), and on degree \(r-1\) the commutator~\eqref{eq:commute}
gives \(UDy=DUy-2y=-2y\), from which the downward induction
of~\eqref{eq:lower} still applies and yields \(y=0\).

Consequently \((r-c_a)x_a=0\) for every \(a\in[p]\). Each remaining term
\(x_a\otimes\eps_a\) with \(c_a=r\) satisfies
\(d_1(x^\circ)(x_a\otimes\eps_a)=(e_a-r)x_a=0\) in \(\BB\) on its own;
subtracting these genuine cycles leaves a cycle in \(F_{r-1}\otimes E\),
which lies in \(\im d_2(x^\circ)\) by exactness below internal degree
\(m\). Finally, the \(\eps_a\)-component of any element of
\(\im d_2(x^\circ)\) is a sum of multiples of \(f_b\) (\(b\ne a\)) by
elements of \(F_{r-1}\) (the domain of \(d_2\) is \(F_{m-2}\otimes\bigwedge^2 E
=F_{r-1}\otimes\bigwedge^2 E\)), every degree-\(r\) monomial of which involves
at least one variable from \(B_b\) and therefore has zero projection to
pure block-\(a\) words of degree \(r\). Hence the classes of
\(\bigoplus_{a:\,c_a=r}E_a\eps_a\) are linearly independent modulo
\(\im d_2(x^\circ)\).
\end{proof}

Under the affine sum constraint \(\sum_{a=1}^p c_a=m\), choosing
\(c=(m-1,1,0,\ldots,0)\) when \(p\ge 2\) produces a non-trivial homology
defect of dimension \(\binom{2r}{r}-\binom{2r}{r+1}\) for \(m\ge 3\)
(where only \(c_1=m-1=r\) matches \(r\)), and of dimension
\(2\big(\binom{2}{1}-\binom{2}{2}\big)=2\) for \(m=2\) (where both
\(c_1=c_2=1=r\) contribute).
When \(p=1\) and \(m\ge 2\), the sole coordinate is \(c_1=m\ne m-1\), so
no defect occurs; when \(m=1\), the short block size \(M=0\) is empty,
\(d_1=(-c_a)_{a=1}^p\) has rank \(1\) with \(1\in\im d_1\), \(d_2\) has
zero domain, and \(\dim\ker d_1=p-1\). Note that
Proposition~\ref{prop:short} establishes sharpness of the uniform block
length in our Koszul exactness step, rather than a universal lower bound
on the support size of every measure satisfying~\eqref{eq:fiber}.

\paragraph{Exact small-order rank comparison.}
Set \(c^{\rm mid}=(m-1,1,0,\ldots,0)\) and define a non-resonant target
\(c^{\rm frac}\) by \(c^{\rm frac}_a=a/(2p+1)\) for \(1\le a<p\) and
\(c^{\rm frac}_p=m-\sum_{a<p}c^{\rm frac}_a\). The table below records
\((\rk d_1,\rk d_2,\rk[d_1\mid\mathbf1],\dim H_1)\) over \(\QQ\) at
\(x^\circ\).

\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
\((m,p)\)& \(M=2m-1\), both & \(M=2m-2\), \(c^{\rm mid}\)
 & \(M=2m-2\), \(c^{\rm frac}\)\\
\midrule
\((2,2)\)&\((13,1,14,0)\)&\((7,1,8,2)\)&\((9,1,10,0)\)\\
\((2,3)\)&\((27,3,28,0)\)&\((16,3,17,2)\)&\((18,3,19,0)\)\\
\((3,2)\)&\((101,11,102,0)\)&\((63,9,64,2)\)&\((65,9,66,0)\)\\
\bottomrule
\end{tabular}
\end{center}

The two short-block columns illustrate~\eqref{eq:short}: in row
\((2,2)\) at \(M=2\), both coordinates of \(c^{\rm mid}=(1,1)\) equal
\(r=1\), so two blocks each contribute a one-dimensional Catalan defect
\(\binom{2}{1}-\binom{2}{2}=1\). Each entry in the table is reproduced
by the companion exact-rational script \texttt{verify\_paper2\_tables.py},
representing \(v(x_j)\) as sum-one coordinate vectors
\((x_{j1},\ldots,x_{jp})\): repeated standard basis vectors at \(x^\circ\),
or the distinct moment-curve points
\((1-\sum_{i=1}^{p-1}t^i,t,\ldots,t^{p-1})\) at \(t=j+1\) (\(1\le j\le N\)).
For \(c^{\rm frac}\) at \(M=2m-1\), these perturbed points yield the same
rank tuple as at \(x^\circ\); moreover, on these perturbed points, every
\(p\)-element subset of \(\{v(x_1),\ldots,v(x_N),c^{\rm frac}\}\) is linearly
independent.

\section{Sharpness of the cost budget}\label{sec:curve}

In the proof of Theorem~\ref{thm:local}, expanding \(k-1\) of the \(k\)
residual factors left a single unexpanded error paired with a multiplier
reading at most \(|S|+k-1\le m-1\) positions. Granting just one extra
unit of cost \(|S|+d=m+1\) removes that last unread position. On any
domain devoid of true solutions, reading all \(m\) positions (\(s=m\),
\(d=1\)) immediately refutes \(R(y)=0\) at cost \(m+1\): fix a basis of
\(V^*\), select for each \(y\) the first coordinate \(\ell_a(R(y))\ne 0\),
and apply \(\ell_a/\ell_a(R(y))\) to \(R(y)\) (whereas on a domain
containing a solution \(R(y)=0\), every zero-constant identity fails at
that point regardless of cost). The next proposition shows that cost
\(m+1\) is equally sharp at every smaller reading size \(0\le s\le m\),
even when \(P/m\) lies in the full-dimensional affine hull.

\begin{proposition}[Sharpness at every reading size]\label{prop:curve}
For every integer \(m\ge 1\) and every \(0\le s\le m\), there exist a
regular parametrization \(\Phi:\AAf^1\to V\) over \(K\) with
\(\aff_K\Phi(K)=V\), a target \(P\in V\), and a nonempty Zariski open
\(\U\subseteq(\AAf^1)^m\) admitting a single-term refutation
\(1=Q(y_S,R(y))\) with \(Q(x,0)=0\), \(|S|=s\), and exact residual
degree \(d=m-s+1\).
\end{proposition}

\begin{proof}
Fix \(S\subseteq[m]\) with \(|S|=s\), put \(q=m-s\), take \(V=K^{q+1}\),
and use the moment curve
\[
 \Phi(t)=(t,t^2,\ldots,t^{q+1}),\qquad P=(0,\ldots,0,1).
\]
Any affine hyperplane containing \(\Phi(K)\) would define a nonconstant
polynomial of degree at most \(q+1\) vanishing on the infinite field
\(K\), so \(\aff_K\Phi(K)=V\). Define polynomials
\(E_0(z)=1\) and \(E_1(z),\ldots,E_{q+1}(z)\in K[z_1,\ldots,z_{q+1}]\)
recursively by Newton's identity
\[
 k E_k(z)=\sum_{j=1}^k(-1)^{j-1}E_{k-j}(z)z_j \qquad(1\le k\le q+1).
\]
When \(z_j=\sum_{\ell=1}^q u_\ell^j\) are the power sums of \(q\)
scalars, differentiating \(\PP(T)=\prod_{\ell=1}^q(1+u_\ell T)\) via
\[
 \PP'(T)=\PP(T)\sum_{\ell=1}^q\frac{u_\ell}{1+u_\ell T}
\]
and comparing coefficients of \(T^{k-1}\) identifies \(E_k(z)\) with
\([T^k]\PP(T)\), whence \(E_{q+1}(z)=0\) identically on the image of the
\(q\)-variable power-sum map (including when \(q=0\) and all power sums are
empty). By induction on \(k\), \(E_k(z)\)
has total degree \(k\) with coefficient \(1/k!\) on \(z_1^k\) and linear
coefficient \((-1)^{k-1}/k\) on \(z_k\).

Set \(\Delta(y_S)=P-\sum_{i\in S}\Phi(y_i)\). When \(y_i=0\) for all
\(i\in S\), we have \(\Delta(0)=P=(0,\ldots,0,1)\), so
\(E_{q+1}(\Delta(0))=(-1)^q/(q+1)\ne 0\). On the nonempty principal open
set \(\U=\{y\in(\AAf^1)^m:E_{q+1}(\Delta(y_S))\ne 0\}\), define
\[
 Q(y_S,r)=1-\frac{E_{q+1}(\Delta(y_S)+r)}{E_{q+1}(\Delta(y_S))} .
\]
Directly \(Q(y_S,0)=0\) and \(\deg_r Q=q+1=m-s+1\), while substituting
\(r=R(y)\) turns \(\Delta(y_S)+R(y)\) into the vector of power sums
\(\sum_{i\notin S}\Phi(y_i)\) of the \(q\) unread coordinates, making
\(E_{q+1}(\Delta(y_S)+R(y))=0\) and \(Q(y_S,R(y))=1\) on \(\U(K)\).
\end{proof}

At \(s=0\), the open condition \(E_{m+1}(P)\ne 0\) holds everywhere and
Proposition~\ref{prop:curve} yields global pure-residual identities; for
\(m=1\) and \(m=2\) these are
\[
 R_1^2-R_2=1,\qquad
 \tfrac{3}{2}R_1 R_2-\tfrac{1}{2}R_1^3-R_3=1 .
\]
Integrating against any balanced measure \(\mu\) satisfying~\eqref{eq:fiber}
when \(R_2=R_1^2\) or similar moment dependencies hold forces specific
higher moments of \(R_1\): on the quadratic and cubic curves above,
evaluating \((1,R_1,R_1^2)\) and \((1,R_1,R_1^2,R_1^3)\) under any
balanced measure gives \((1,0,1)\) and \((1,0,0,-2)\), respectively
(whereas a nonzero higher moment for one particular measure on a
solvable scalar problem, such as variance \(1/4\) or \(2/3\) for the
uniform measure on \(\{1,\ldots,p\}\) around its mean at \(p=2,3\), does
not by itself preclude a solution).

Notice that Proposition~\ref{prop:curve} varies the ambient curve with
\(q=m-s\). When one instead fixes the parametrization of ordinary
products of \(n\) linear forms and asks solely for \emph{pure-residual
polynomials} (\(s=0\), no dependence on \(y\)), classical prolongation
bounds for secant ideals~\cite{SimisUlrich,Sidman} combined with the
low-degree injectivity of the Hermite--Hadamard--Howe plethysm
map~\cite{Hadamard,MullerNeunhoffer,Landsberg} already exclude pure
polynomial equations of much higher degree---forcing degree strictly
above \(2m\), \(3m\), and \(4m\) for \(n\ge 2\), \(n\ge 3\), and
\(n\ge 4\), respectively (see Section~\ref{sec:context}). What classical
secant degree bounds do \emph{not} control are mixed local identities
\eqref{eq:linear}--\eqref{eq:poly} with \(1\le |S_\lambda|\le m-1\) and
arbitrary non-polynomial local coefficient functions on open subsets
\(\U\subseteq Y^m\), which Theorem~\ref{thm:local} rules out uniformly
up to total budget \(m\).

\section{Ordinary products and the permanent}\label{sec:chow}

Let \(V\) now be the space of homogeneous forms of degree \(n\ge 2\) in
\(b_0\) commuting variables over \(K\). An ordinary product summand is a
product of \(n\) linear forms, which we treat in both unweighted and
explicitly weighted parametrizations:
\[
 \begin{aligned}
 Y&=\AAf^{nb_0}, & \Phi(L)&=L_1\cdots L_n,\\
 Y'&=\GG_m\times Y, & \Phi'(\lambda,L)&=\lambda L_1\cdots L_n .
 \end{aligned}
\]
Here \(\GG_m=\{(u,v)\in\AAf^2:uv=1\}\) is the multiplicative group.
Although a nonzero scalar \(\lambda\) can always be absorbed into \(L_1\)
over \(K\) without root extraction, keeping \(Y'\) shows that allowing a
local multiplier to read the explicit weight \(\lambda_i\) of each read
position \(i\in S_\lambda\) grants no extra refutation power. Linear
factors within a summand may mix all \(b_0\) variables freely, repeat,
vanish, or be proportional, and every commutative monomial coefficient of
\(L_1\cdots L_n\) is expanded exactly. Both \(K[Y]\) and the Laurent
coordinate ring \(K[Y']\) are domains with Zariski dense \(K\)-points,
and since their images contain \(0\) as well as every degree-\(n\)
monomial (hence a basis of \(V\)), we have
\(\aff_K\Phi(Y(K))=\aff_K\Phi'(Y'(K))=V\). Theorem~\ref{thm:local}
therefore applies to every target \(P\in V\) and every \(m\ge 1\).

\subsection{A self-contained bound for pure-residual polynomials}

Before turning to the permanent, we record an elementary,
characteristic-zero polarization proof of the base pure-residual degree
\(2m\) bound on open subsets of \(Y^m\) and \((Y')^m\), avoiding
geometric closures or binary factorizations over \(\overline K\). As
noted at the end of Section~\ref{sec:curve} and detailed in
Section~\ref{sec:context}, classical secant-ideal theorems
\cite{SimisUlrich,Sidman,Guan,GuanBrill,Landsberg} supersede this
pure-polynomial bound for \(n\ge 3\) (giving \(>3m\) for \(n\ge 3\) and
\(>4m\) for \(n\ge 4\)); we include Proposition~\ref{prop:pure} purely
as a self-contained baseline contrasting pure-residual polynomials with
the mixed non-polynomial local identities of Theorem~\ref{thm:local}.

\begin{proposition}[Pure residuals]\label{prop:pure}
If a polynomial \(f\in K[V]\) of total degree at most \(2m\) vanishes on
\(\sum_{i=1}^m\Phi(y_i)\) (or \(\sum_{i=1}^m\Phi'(y_i')\)) across a
nonempty Zariski open subset of \(Y^m\) (respectively \((Y')^m\)), then
\(f=0\). In particular, no polynomial \(Q\in K[V]\) of degree at most
\(2m\) with \(Q(0)=0\) satisfies \(Q(R(y))=1\) on such an open set.
\end{proposition}

\begin{proof}
Because \(Y^m\) and \((Y')^m\) have integral coordinate rings with dense
\(K\)-points, the pullback of \(f\) vanishes identically in the ambient
coordinate ring---namely in the polynomial ring of factor coefficients,
or in the Laurent polynomial ring over it when explicit weights are
present. Since the ordinary polynomial ring embeds into the Laurent ring,
we may specialize all weights \(\lambda_i\) to \(1\) \emph{only after}
extending the identity to the full ring (the prescribed open set in
\((Y')^m\) could have required \(\lambda_1\ne 1\)).

Geometrically, every binary degree-\(n\) form over \(\overline K\) splits,
placing the \(2m\)-th secant of the Veronese variety inside the \(m\)-th
secant of the Chow variety; over \(K\) itself we verify the same testing
power algebraically without splitting binary forms. For any two linear
forms \(a,b\) and indeterminates \(h,t_1,\ldots,t_n\), expanding
\[
 h\prod_{j=1}^n(a+t_j b)
   =\sum_{k=0}^n h e_k(t)a^{n-k}b^k
\]
expresses the binary coefficients via the elementary symmetric
polynomials \(e_k(t)\) (\(e_0=1\)). Under lexicographic term order on
\((h,t_1,\ldots,t_n)\), the leading monomial of \(e_k(t)\) is
\(t_1\cdots t_k\), so a monomial \(C_0^{\alpha_0}\cdots C_n^{\alpha_n}\)
substitutes to a polynomial whose leading exponent vector is
\[
 \left(\sum_{k=0}^n\alpha_k,\ \sum_{k=1}^n\alpha_k,\ \ldots,\ \alpha_n\right).
\]
Adjacent differences uniquely recover \((\alpha_0,\ldots,\alpha_n)\),
so the substitution map \(C_k\mapsto h e_k(t)\) from
\(K[C_0,\ldots,C_n]\) into \(K[h,t_1,\ldots,t_n]\) is injective; taking
disjoint variable sets across the \(m\) summands gives simultaneous
injectivity on \(m\) arbitrary binary forms. Retaining only the extreme terms \(C_0 a^n + C_n b^n\) in
each binary block implies that \(f\) vanishes identically on sums of
\(2m\) independently scaled \(n\)-th powers of linear forms.

For each homogeneous degree \(1\le d\le 2m\), pad the remaining \(2m-d\)
slots with zeros and extract the multilinear coefficient
\[
 [s_1\cdots s_d]\,f\left(\sum_{j=1}^d s_j a_j^n\right),
\]
which receives contributions solely from the degree-\(d\) homogeneous
part \(f_d\) and equals its symmetric multilinear polarization evaluated
on \((a_1^n,\ldots,a_d^n)\). In characteristic zero, \(n\)-th powers of
linear forms span \(V\), because any linear functional annihilating
\((\sum_i u_i X_i)^n\) for all scalars \(u_i\) annihilates every
degree-\(n\) monomial upon dividing by nonzero multinomial coefficients.
Hence the polarization of \(f_d\) vanishes on \(V^d\); specializing to
the diagonal gives \(d!\,f_d=0\), whence \(f_d=0\) for \(1\le d\le 2m\),
and evaluating at \(0\) kills \(f_0\). Finally, if \(Q(R)=1\) with
\(Q(0)=0\) and \(\deg Q\le 2m\), then \(f(Z)=1-Q(Z-P)\) would vanish on
the open image while satisfying \(f(P)=1\).
\end{proof}

Proposition~\ref{prop:pure} concerns global polynomials in \(R\) alone:
it neither lifts the mixed local budget \(|S_\lambda|+d_\lambda\le m\)
of Theorem~\ref{thm:local} to \(2m\), nor requires a balanced measure
\(\mu\) from~\eqref{eq:fiber} to annihilate residual powers up to \(2m\).

\subsection{General-position wrong tables for the permanent}

Specialize now to \(b_0=n^2\) with variables \(X=(X_{ij})_{1\le i,j\le n}\)
and target
\[
 P=\perm_n(X)=\sum_{\sigma\in S_n}\prod_{j=1}^n X_{\sigma(j),j},
 \qquad G=2^{n-1}.
\]
We refer to the \(n!\) monomials \(\prod_{j=1}^n X_{\sigma(j),j}\) as
\emph{matchings}. The ordinary exact Chow rank
\(\mathrm{ChowRank}_K(\perm_n)\) is the smallest \(m\) such that
\(\perm_n\) equals a sum of \(m\) products of \(n\) linear forms over
\(K\). Classical results sandwich this quantity between the middle
partial-derivative (catalecticant flattening) lower bound of Nisan and
Wigderson~\cite{NisanWigderson} (see also Landsberg~\cite[Section~7.2.2]{Landsberg})
and Glynn's polarization upper bound~\cite{Glynn}:
\[
 \binom{n}{\lfloor n/2\rfloor}
 \le \mathrm{ChowRank}_K(\perm_n)
 \le 2^{n-1}.
\]

\begin{corollary}\label{cor:ordinary}
For \(n\ge 2\) and \(1\le m<G=2^{n-1}\), in either parametrization \(Y\)
or \(Y'\) and inside any prescribed nonempty Zariski open set, the
signed measure \(\mu\) of~\eqref{eq:fiber} may be chosen so that every
table in its support satisfies
\begin{equation}\label{eq:general}
 \rk(\text{factor matrix of summand }i)=n\quad(1\le i\le m),
 \qquad \rk[F_1\ \cdots\ F_m\ P]=m+1 ,
\end{equation}
where the factor matrix of summand \(i\) has size \(n\times n^2\) and
\(F_1,\ldots,F_m,P\) are viewed as full coefficient vectors in all
\(\binom{n^2+n-1}{n}\) monomial coordinates. In particular, no
reweighting of the summands of any table in the support can produce
\(\perm_n\).
\end{corollary}

\begin{proof}
Both conditions in~\eqref{eq:general} are defined by the nonvanishing of
minors and hence cut out Zariski open subsets. Choose either \(X_{1j}\)
or \(X_{2j}\) in each column \(1\le j\le n-1\), and fix \(X_{1n}\) in
column \(n\). The resulting \(G=2^{n-1}\) distinct monomials each have
\(n\) linearly independent column-disjoint factors; for \(n\ge 3\) every
one of them repeats row \(1\) or row \(2\) and is therefore not a
matching, while for \(n=2\) discarding the single matching \(X_{21}X_{12}\)
still leaves \(G-1=1\) nonmatching monomial. Choosing any \(m\) of these
nonmatching monomials with unit weights certifies that the open locus
defined by~\eqref{eq:general} is nonempty (and remains nonempty even if
one further requires all \(n^3\) factor coefficients to be nonzero).
Intersecting this open locus with the prescribed \(\U\) and applying
Theorem~\ref{thm:local} yields the corollary.
\end{proof}

Thus every table in the support consists of \(m\) nonzero, distinct,
linearly independent products whose span misses \(\perm_n\) (we do not
impose joint independence of all \(mn\) linear forms, which fails as soon
as \(m>n\)). Restricting to \(1\le m<G\) covers all lengths below
Glynn's upper bound using the convenient two-row witness monomials
above. Here general position is a property enforced on the witness
tables, not an assumption about putative shortest decompositions of
\(\perm_n\).

\paragraph{Comparison with Glynn's sign formula.}
At length \(m=G=2^{n-1}\), Glynn's identity~\cite{Glynn} writes
\(\perm_n=\sum_\eps F_\eps\) using the \(G\) signed products
\[
 F_\eps=\frac{\prod_{i=1}^n\eps_i}{G}
 \prod_{j=1}^n\left(\sum_{i=1}^n\eps_i X_{ij}\right),
 \qquad \eps_1=1,\qquad \eps_i\in\{1,-1\}\ (2\le i\le n).
\]
Because factor \(j\) uses only column \(j\), only columnwise monomials
with one variable per column appear, and a columnwise monomial with row
multiplicities \((r_1,\ldots,r_n)\) receives total coefficient
\[
 2^{1-n}\prod_{i=2}^n\bigl(1+(-1)^{r_i+1}\bigr).
\]
Nonvanishing requires \(r_2,\ldots,r_n\) all to be odd positive integers;
since \(\sum_{i=1}^n r_i=n\) and switching any \(r_i\) from \(1\) to
\(3\) would leave at most \(n-3\) for the remaining \(n-1\) rows, we get
\(r_2=\cdots=r_n=1\) and hence \(r_1=1\), recovering the \(n!\) matchings
with coefficient one. A point mass concentrated on Glynn's \(G\)-tuple
directly satisfies~\eqref{eq:fiber} with \(R=0\). For \(n=10\), for
example, Corollary~\ref{cor:ordinary} rules out all local refutations of
cost at most \(m\) at every length \(1\le m\le 511\) via genuinely wrong
tables, while at \(m=512\) Glynn's table is an exact solution (verifiable
across all \(10^{10}\) columnwise words by checking just \(2^9=512\)
parity masks against \(\binom{19}{10}=92{,}378\) row-count partitions).
Of course, balanced signed measures at \(m\le 511\) provide no evidence
for actual decompositions shorter than \(512\).

\paragraph{Deleting one sign vector.}
Restricting the family of allowed summands differs sharply from
restricting how many positions a test reads. Fix \(q\) columns
(\(0\le q\le n-1\)) and consider the unweighted \(q\)-fold products of
Glynn's linear forms on those columns, padded by \(X_{1j}\) on the
remaining \(n-q\) columns. Across the \(G\) sign vectors \(\eps\), the
resulting coefficient vectors are the characters
\(\prod_{i\in J}\eps_i\) indexed by subsets \(J\subseteq\{2,\ldots,n\}\)
with \(|J|\le q\). Orthogonality of characters on \(\{\pm 1\}^{n-1}\)
shows that this block has rank \(\sum_{j=0}^q\binom{n-1}{j}\). Deleting
the single all-ones vector \(\eps=(1,\ldots,1)\) lowers the rank only by
the dimension of functions supported solely at that point whose Fourier
expansion lies in degree at most \(q\); because the point indicator
\(G^{-1}\sum_{J\subseteq\{2,\ldots,n\}}\prod_{i\in J}\eps_i\) has nonzero
weight on the top character \(J=\{2,\ldots,n\}\), the rank is unchanged
for \(0\le q\le n-2\) and drops by \(1\) at \(q=n-1\). Taking the
external direct sum of these evaluation blocks over all \(\binom{n}{q}\)
column subsets of size \(q\) therefore produces zero rank loss for
\(0\le q\le n-2\) and rank loss \(\binom{n}{n-1}=n\) at \(q=n-1\). Such
rank drops within Glynn's finite sign family place no constraint on
arbitrary linear factors.

\paragraph{Compatibility with global derivative lower bounds.}
In any genuine decomposition \(P=\sum_{i=1}^m F_i\), the span
\(\partial_k P\) of order-\(k\) partial derivatives of \(P\) is contained
in \(\sum_{i=1}^m\partial_k F_i\) on \emph{that single table}. Applying
Nisan and Wigderson's dimension count~\cite{NisanWigderson,Landsberg} at
\(k=\lfloor n/2\rfloor\) yields \(m\ge\binom{n}{\lfloor n/2\rfloor}\),
and for \(n=3\) geometric analysis of Fano schemes by Ilten and
Teitler~\cite{IltenTeitler} strengthens the lower bound from \(3\) to
the exact value \(\mathrm{ChowRank}_K(\perm_3)=4\). Neither global bound
conflicts with Corollary~\ref{cor:ordinary}: testing subspace inclusion
\(\partial_k P\subseteq\sum_{i=1}^m\partial_k F_i\) (or evaluating a
catalecticant minor of \(\sum_{i=1}^m F_i\)) inspects all \(m\) summands
simultaneously, whereas differentiating~\eqref{eq:fiber} with respect to
\(X\) yields only a signed average \(\sum_{y:\,y_{-i}=\eta}\mu_y\partial_k R(y)=0\)
across distinct tables. Conversely, the local barrier proved here yields
no new lower bound on unrestricted \(\mathrm{ChowRank}_K(\perm_n)\).

\section{A single seed and a strict separation}\label{sec:seed}

In Corollary~\ref{cor:ordinary}, wrong tables were selected inside the
full parameter space by intersecting with an open minor condition. We
now construct a torus-orbit family generated by a single seed product on
which \emph{every} table of length \(m<2^{n-1}\) is provably wrong, yet
the normalized subfamily satisfies Condition~\textup{(a)} of
Theorem~\ref{thm:local} and therefore defeats every local refutation of
cost at most \(m\) on every nonempty open subset.

Fix one ordinary product \(F=\prod_{a=1}^n L_a\) over \(K\) in the
\(n^2\) matrix variables \(X_{ij}\), where each factor \(L_a\) may
involve all \(n^2\) variables. For each map \(\rho:[n]\to[n]\), write
\(X^\rho=\prod_{j=1}^n X_{\rho(j),j}\) and \(f_\rho=[X^\rho]F\), and
assume the columnwise full-support condition
\begin{equation}\label{eq:seed}
 f_\sigma=c\ne 0\quad(\sigma\in S_n),\qquad
 f_\rho\ne 0\quad(\rho:[n]\to[n]),
\end{equation}
placing no restriction on coefficients of monomials that repeat columns.
Define the scaled summands and their matching-normalized counterparts on
the torus by
\begin{equation}\label{eq:torus}
 F_{\alpha,\beta,\lambda}=\lambda F\bigl((\alpha_i\beta_j X_{ij})_{i,j=1}^n\bigr),
 \qquad
 \Psi(\alpha,\beta)=
 \frac{F\bigl((\alpha_i\beta_j X_{ij})_{i,j=1}^n\bigr)}
      {m c\prod_{i=1}^n\alpha_i\prod_{j=1}^n\beta_j},
\end{equation}
where \(\lambda,\alpha_i,\beta_j\in\GG_m\). Each table position chooses
its own torus parameters independently.

\begin{theorem}[Separation on one torus]\label{thm:seed}
Assume~\eqref{eq:seed}. Every exact representation of \(P=\perm_n\) over
\(K\) as a sum of \(m\) scaled summands \(F_{\alpha_h,\beta_h,\lambda_h}\)
from~\eqref{eq:torus} satisfies \(m\ge G=2^{n-1}\). Nevertheless, for
every integer \(1\le m<G\), the normalized map
\(\Psi:\GG_m^{2n}\to V\) satisfies~\eqref{eq:fiber} via a finite signed
measure on every nonempty Zariski open subset of \((\GG_m^{2n})^m\):
although every table in that space fails to equal \(\perm_n\) and every
matching coefficient of \(\sum_{h=1}^m\Psi(\alpha_h,\beta_h)\) is pinned
identically to \(1\), neither~\eqref{eq:linear} nor~\eqref{eq:poly} can
refute \(\sum_{h=1}^m\Psi(\alpha_h,\beta_h)=\perm_n\) on any nonempty
open set.
\end{theorem}

\begin{proof}
Suppose first that \(\perm_n=\sum_{h=1}^m F_{\alpha_h,\beta_h,\lambda_h}\)
holds exactly over \(K\). Set \(I=\{2,\ldots,n\}\), and for each summand
\(h\in[m]\) put
\[
 \gamma_h=\lambda_h c\prod_{i=1}^n\alpha_{hi}\prod_{j=1}^n\beta_{hj},
 \quad
 u_{hi}=\frac{\alpha_{hi}}{\alpha_{h1}}\ (2\le i\le n),
 \quad
 u_h^J=\prod_{i\in J}u_{hi}\ (J\subseteq I).
\]
Comparing coefficients on any matching gives \(\sum_{h=1}^m\gamma_h=1\).
For a columnwise word \(X^\rho\) with row multiplicities
\(r_i=|\rho^{-1}(i)|\), each column index \(1,\ldots,n\) appears once,
and \(\sum_{i=1}^n r_i=n\) implies
\(\prod_{i=1}^n\alpha_{hi}^{r_i}
 =(\prod_{i=1}^n\alpha_{hi})\prod_{i=2}^n u_{hi}^{r_i-1}\) because the
exponent of \(\alpha_{h1}\) on both sides is
\(r_1=n-\sum_{i=2}^n r_i=1-\sum_{i=2}^n(r_i-1)\). Hence the coefficient
of \(X^\rho\) in the sum equals
\begin{equation}\label{eq:row}
 [X^\rho]\sum_{h=1}^m F_{\alpha_h,\beta_h,\lambda_h}
 =\frac{f_\rho}{c}\sum_{h=1}^m\gamma_h\prod_{i=2}^n u_{hi}^{r_i-1}.
\end{equation}

Order the \(G=2^{n-1}\) subsets of \(I=\{2,\ldots,n\}\) by nondecreasing
cardinality, breaking ties among equal-size subsets by a fixed total
order used for both rows and columns, and form the \(G\times G\) ratio
matrix
\[
 \Gamma_{J_1,J_2}=\sum_{h=1}^m\gamma_h\frac{u_h^{J_1}}{u_h^{J_2}}
 \qquad(J_1,J_2\subseteq I).
\]
Along the diagonal \(J_1=J_2\), every term has \(u_h^{J_1}/u_h^{J_1}=1\),
giving \(\Gamma_{J_1,J_1}=\sum_{h=1}^m\gamma_h=1\). Whenever \(J_1\)
strictly precedes \(J_2\) in our order, we have \(|J_1|\le |J_2|\) and
\(J_1\ne J_2\); define row multiplicities
\begin{equation}\label{eq:counts}
 r_i=1+\ind{i\in J_1}-\ind{i\in J_2}\quad(2\le i\le n),\qquad
 r_1=1-|J_1|+|J_2| .
\end{equation}
Because \(|J_1|\le |J_2|\), every \(r_i\) (\(1\le i\le n\)) is a
nonnegative integer, \(\sum_{i=1}^n r_i=n\), and \(J_1\ne J_2\) ensures
that \((r_1,\ldots,r_n)\ne(1,\ldots,1)\) even when \(|J_1|=|J_2|\).
Listing each row \(i\) exactly \(r_i\) times and assigning this list to
columns \(1,\ldots,n\) defines a nonmatching map \(\rho:[n]\to[n]\).
Since \([X^\rho]\perm_n=0\) and \(f_\rho\ne 0\) by~\eqref{eq:seed},
Equation~\eqref{eq:row} forces \(\Gamma_{J_1,J_2}=0\) strictly above the
diagonal.

Below the diagonal (\(|J_1|>|J_2|\)), the formula~\eqref{eq:counts}
yields \(r_1\le 0\), and when \(r_1<0\) (such as \(r=(-1,2,2)\) for the
bottom-left pair \((\{2,3\},\varnothing)\) at \(n=3\)) no corresponding
monomial exists; we simply leave the algebraic expression
\(\Gamma_{J_1,J_2}\) untouched there, because a lower-triangular matrix
with unit diagonal already has determinant one:
\[
 1=\det\Gamma,\qquad
 \Gamma=\sum_{h=1}^m\gamma_h\,(u_h^{J_1})_{J_1}\,(1/u_h^{J_2})_{J_2}^{\tr},
 \qquad G=\rk\Gamma\le m .
\]
Notice that this rank bound stays entirely over \(K\), requires neither
positivity nor distinctness of torus nodes nor linear independence of the
seed factors \(L_a\), and depends on exactness of the sum (for example,
a single node \(u_h=\mathbf1\) with \(\gamma_1=1\) produces the rank-one
all-ones matrix, whereas \(\Gamma\) is constructed from the table nodes
rather than by a fixed linear flattening map on \(V\)).

\paragraph{Affine hull membership via Laurent quadrature.}
Now fix \(1\le m<G\). By definition of \(\Psi\), every matching has
coefficient \(1/m\) in \(\Psi(\alpha,\beta)\), so on every table the
sum \(\sum_{h=1}^m\Psi(\alpha_h,\beta_h)\) has coefficient \(1\) on each
matching (in particular, \(t=[X_{11}\cdots X_{nn}]\sum_{h=1}^m\Psi(\alpha_h,\beta_h)=1\)
identically) while failing to equal \(\perm_n\) by the lower bound just
proved. Because \(\Psi(\alpha,\beta)\) is homogeneous of degree zero in
\(\alpha\) and in \(\beta\), rescaling rows by \(\alpha_1^{-1}\) and
columns by \(\beta_1^{-1}\) cancels \((\alpha_1\beta_1)^n\) between
numerator and denominator, allowing us to restrict to \(\alpha_1=\beta_1=1\)
over \(K\) without extracting \(n\)-th roots.

On the subtorus \(\alpha_1=\beta_1=1\), any degree-\(n\) monomial in
\(X\) with seed coefficient \(a\), row counts \((r_1,\ldots,r_n)\), and
column counts \((s_1,\ldots,s_n)\) appears in \(\Psi(1,\alpha_2,\ldots,\alpha_n,1,\beta_2,\ldots,\beta_n)\)
with coefficient
\[
 \frac{a}{m c}\prod_{i=2}^n\alpha_i^{r_i-1}
              \prod_{j=2}^n\beta_j^{s_j-1},
\]
where every exponent \(r_i-1\) and \(s_j-1\) lies in
\(\{-1,0,\ldots,n-1\}\). Since \(K\) is infinite, we may pick \(n+1\)
distinct nonzero scalars \(x_0,\ldots,x_n\in K^\times\) and solve over
\(K\) the \((n+1)\times(n+1)\) linear quadrature system
\begin{equation}\label{eq:quadrature}
 \sum_{l=0}^n q_l x_l^e=\ind{e=0}\qquad(-1\le e\le n-1),
\end{equation}
whose coefficient matrix becomes a nonsingular Vandermonde matrix in
degrees \(0,\ldots,n\) upon multiplying column \(l\) by \(x_l\). At
\(e=0\) we have \(\sum_{l=0}^n q_l=1\). Forming the \((2n-2)\)-fold
product weight \(\prod_{i=2}^n q_{l_i}\prod_{j=2}^n q_{l'_j}\) across
\((K^\times)^{2n-2}\) annihilates every monomial for which some
\(r_i\ne 1\) (\(i\ge 2\)) or some \(s_j\ne 1\) (\(j\ge 2\)); for the
surviving degree-\(n\) monomials, \(\sum_{i=1}^n r_i=\sum_{j=1}^n s_j=n\)
forces \(r_1=s_1=1\) as well, leaving precisely the \(n!\) matchings,
each with coefficient \(1/m\). Thus
\[
 P/m\in\aff_K\Psi\bigl((K^\times)^{2n}\bigr).
\]
Here the \((n+1)^{2n-2}\) quadrature nodes are not a candidate table of
length \(m\); rather, their size is independent of \(m\) and they serve
solely to certify Condition~\textup{(a)} of Theorem~\ref{thm:local} for
the single-summand map \(\Psi\). Because \(\GG_m^{2n}\) is an
irreducible reduced affine variety over \(K\) with dense \(K\)-points and
\(\Psi\) is regular on it, Theorem~\ref{thm:local} produces the asserted
signed measure on every nonempty Zariski open subset of
\((\GG_m^{2n})^m\).
\end{proof}

One may again enforce linear independence of the \(m<G\) summands on
each witness table: since \(P\in\Span_K\Psi((K^\times)^{2n})\) and no
fewer than \(G\) elements of the image can span \(P\), we have
\(\dim\Span_K\Psi((K^\times)^{2n})\ge G>m\), making linear independence
of \(m\) image vectors a nonempty open condition on \((\GG_m^{2n})^m\)
(and torus scaling preserves factor rank \(n\) whenever the seed \(F\)
itself has independent factors). Of course, the lower bound of
Theorem~\ref{thm:seed} applies to decompositions sharing a common seed
and does not bound sums of products built from unrelated seeds.

\subsection{Necessity of row and column scalings}

While the triangular lower bound \(m\ge 2^{n-1}\) remains valid on any
subfamily of torus scalings (including row scaling alone, where
\(\beta=\mathbf1\)), affine hull membership \(P/m\in\aff_K\Psi\) can fail
if column scalings are omitted on a seed containing repeated-column
monomials. Consider the explicit dense seed
\begin{equation}\label{eq:dense}
 F=\prod_{a=1}^n\left(\sum_{i,j=1}^n a^{j-1}X_{ij}\right).
\end{equation}
All \(n^3\) factor coefficients are positive integers, restricting the
factor matrix to any single row of \(X\) gives an invertible
\(n\times n\) Vandermonde matrix, and every columnwise monomial
\(X^\rho\) has the exact same positive coefficient
\(c=\sum_{\sigma\in S_n}\prod_{a=1}^n a^{\sigma(a)-1}>0\), satisfying
\eqref{eq:seed}. However, the single-column matching-row monomial
\(\prod_{i=1}^n X_{i1}\) uses each row once and has coefficient \(n!\) in
\(F\). Under row scaling alone (\(\beta=\mathbf1\)), its coefficient in
\(\Psi(\alpha,\mathbf1)\) is invariant and equals \(n!/(mc)\), so its
residual coordinate is fixed at \(n!/(c)-0=n!/c\ne 0\) on every table,
allowing a single constant linear multiplier to refute the equation.

Conversely, if a seed involves only columnwise monomials (for instance,
when factor \(j\) uses only column \(j\)), row scaling alone suffices.
Even for mixed-column seeds, \(2n-2\) independent torus parameters are a
convenient uniform choice rather than a minimal dimension: numbering the
\(2n-2\) free axes \(j=0,\ldots,2n-3\) and restricting to the
one-dimensional Kronecker subtorus \(t\mapsto(t^{(n+1)^j})_j\) keeps all
exponent vectors in \(\{-1,0,\ldots,n-1\}^{2n-2}\) distinct (since
shifting each digit by \(+1\) produces unique base-\((n+1)\) expansions),
so finite Laurent interpolation on \(K^\times\) already extracts the
constant term along a one-dimensional torus.

\subsection{Pure-residual determinant refutations on the scaled family}

Whereas Proposition~\ref{prop:pure} forbade pure-residual polynomial
refutations up to degree \(2m\) on open subsets of the \emph{full}
ordinary product space, restricting to the closed single-seed family
\eqref{eq:torus} allows pure-residual determinant refutations already at
degree \(m+1\) whenever \(m+1\le n\). Note that while the lower-triangular
proof of Theorem~\ref{thm:seed} needed \(f_\rho\ne 0\) only for the row
counts~\eqref{eq:counts} occurring strictly above the diagonal, a minor
on singletons uses entries on \emph{both} sides of the diagonal and
therefore invokes full columnwise support~\eqref{eq:seed}.

\begin{proposition}\label{prop:minor}
Assume the full columnwise support condition~\eqref{eq:seed} and
\(1\le m\le n-1\). On the scaled family~\eqref{eq:torus}, there exists a
pure-residual polynomial \(Q\in K[V]\) of exact degree \(m+1\) with
\(Q(0)=0\) such that \(Q(R)=1\) holds for every \(m\)-term sum of
summands from~\eqref{eq:torus}.
\end{proposition}

\begin{proof}
Select \(m+1\) subset indices from the list
\(\varnothing,\{2\},\{3\},\ldots,\{n\}\). Because any two subsets
\(J_1,J_2\) in this list have cardinalities in \(\{0,1\}\), we have
\(|J_1|-|J_2|\le 1\) in \emph{both} orders, so~\eqref{eq:counts} assigns
nonnegative row counts \((r_1,\ldots,r_n)\) summing to \(n\) to every
ordered pair \((J_1,J_2)\) (including \(r_1=0,r_i=2\) for
\((\{i\},\varnothing)\) and both off-diagonal directions for distinct
singletons \(\{i\},\{i'\}\)). Fix one matching \(\rho\) for all diagonal
pairs \((J_1,J_1)\), and for each off-diagonal pair \((J_1,J_2)\) fix a
map \(\rho:[n]\to[n]\) realizing its row counts~\eqref{eq:counts}; by
\eqref{eq:seed}, \(f_\rho\ne 0\) in every slot. Define the linear matrix
map \(\MM:V\to K^{(m+1)\times(m+1)}\) by
\[
 \MM(Z)_{J_1,J_2}=\frac{c}{f_\rho}[X^\rho]Z .
\]
Then \(\MM(P)=I_{m+1}\), whereas~\eqref{eq:row} maps each scaled summand
\(F_{\alpha_h,\beta_h,\lambda_h}\) to the rank-one matrix
\(\gamma_h(u_h^{J_1})_{J_1}(1/u_h^{J_2})_{J_2}^{\tr}\). Any sum \(Z\) of
\(m\) such summands has \(\rk\MM(Z)\le m<m+1\), hence \(\det\MM(Z)=0\).
Setting \(Q(r)=1-\det\MM(P+r)\) gives \(Q(0)=1-\det I_{m+1}=0\),
\(Q(R)=1\) on every \(m\)-term sum from~\eqref{eq:torus}, and
\(Q(xP)=1-(1+x)^{m+1}\), confirming \(\deg Q=m+1\).
\end{proof}

To see why off-diagonal reverse support cannot be omitted in
Proposition~\ref{prop:minor}, take \(n=2\) and form \(F=L_1 L_2\) from
the row-major coefficient vectors \((1,1,1,1)\) and \((3,1,1,-1)\):
here both matchings have coefficient \(2\), the repeated first-row word
\(X_{11}X_{12}\) has coefficient \(4\), and the repeated second-row word
\(X_{21}X_{22}\) has coefficient \(0\), so the \(2\times 2\) triangular
lower bound of Theorem~\ref{thm:seed} still works via \(X_{11}X_{12}\),
whereas dividing by \(f_\rho\) at \((\{2\},\varnothing)\) is impossible.
Under full support~\eqref{eq:seed} (such as the dense seed~\eqref{eq:dense}),
Proposition~\ref{prop:minor} applies to \(m=1,n\ge 2\) and
\(m=2,n\ge 3\); for instance, at \(n=3\) with seed~\eqref{eq:dense} and
nodes \(\alpha=(1,l,l+1)\), \(\beta=(1,l+2,l+4)\) at \(l=2,5\), one node
gives \(\rk\MM=1\) on \(\{\varnothing,\{2\}\}\) and the two nodes
together give \(\rk\MM=2\) on \(\{\varnothing,\{2\},\{3\}\}\), whereas
\(\MM(P)\) has rank \(2\) and \(3\), respectively.

\subsection{Non-uniqueness of subdiagonal ratio entries}

One can also verify directly that the subdiagonal entries of \(\Gamma\)
missing physical monomials are not determined by the polynomial sum
alone. Take the dense seed~\eqref{eq:dense} with quadrature nodes
\(2,\ldots,n+2\) in~\eqref{eq:quadrature}, and perturb the resulting
affine representation of \(P\) by adding a zero-sum measure supported on
the \(n+2\) nodes \(\alpha_1=l\in\{2,\ldots,n+3\}\) (all other torus
coordinates equal to \(1\)) with weights
\[
 \delta_l=\frac{l}{\prod_{j\ne l}(l-j)}
 \qquad(2\le l\le n+3).
\]
Reading the coefficient of \(X^{n+1}\) in the Lagrange interpolant of
\(X^{e+1}\) through those \(n+2\) nodes shows that
\(\sum_{l=2}^{n+3}\delta_l l^e=0\) for all \(-1\le e\le n-1\), so adding
this signed node list leaves the summed polynomial \(P\) completely
unchanged. In the ratio matrix \(\Gamma\), however, \(\alpha_1\) carries
exponent \(|J_2|-|J_1|\); for every \(n\ge 3\), this reaches
\(1-n<-1\) at the bottom-left corner \((I,\varnothing)\). Whereas the
unperturbed product quadrature gives \(\Gamma_{I,\varnothing}=0\), the
perturbed exact representation (supported on the full node count in column
\emph{Nodes}) contributes \(\sum_{l=2}^{n+3}\delta_l l^{1-n}\ne 0\). The
table below records these values for \(n=3,4,5\) (checked in
\texttt{verify\_paper2\_tables.py}), together with the corresponding
local-refutation budget \(m=G-1\) (not the representation length, which is
given in the \emph{Nodes} column) and the ambient degree-\(n\) monomial
counts.

\begin{center}
\begin{tabular}{@{}rrrrrc@{}}
\toprule
\(n\)&\(m\)& Monomials & Nodes & \(\rk\Gamma\) & \(\Gamma_{I,\varnothing}\)\\
\midrule
3&3&165&261&4&\(1/720\)\\
4&7&3,876&15,631&8&\(-223/705600\)\\
5&15&118,755&1,679,623&16&\(1227199/28449792000\)\\
\bottomrule
\end{tabular}
\end{center}

Hence two exact torus representations of the very same permanent can
have different bottom-left ratio entries, confirming that \(\Gamma\)
cannot be realized as a linear flattening of the summed polynomial alone.

\section{A rational witness for the cubic permanent}\label{sec:rational}

At \(n=3\), Glynn's sign formula expresses \(\perm_3\) as a sum of four
products, and Ilten and Teitler~\cite{IltenTeitler} proved via Fano
schemes that both the product rank (ordinary exact Chow rank) and the
border product rank of \(\perm_3\) are equal to \(4\). Thus at \(m=3\)
no three-term product decomposition exists. Below we make the local
multiplier barrier concrete over \(\QQ\) by constructing a pool of
\(28\) explicit rational products---far smaller than the uniform Boolean
pool bound \(N=(2m-1)p\)---such that every triple of products from the
pool is linearly independent of \(\perm_3\), yet every ordered pair
admits \(26\) completions whose weighted residuals cancel across all
\(165\) cubic coordinates.

\subsection{The pool of twenty-eight rational products}

For each integer \(t\in\{3,4,\ldots,30\}\), define rational row weights
and column-separated cubic products by
\[
 (u_t,v_t,w_t)=(1-2t-t^2,\,1+2t-t^2,\,1+t^2),\qquad
 F_t=\frac{\prod_{j=1}^3(u_t X_{1j}+v_t X_{2j}+w_t X_{3j})}
          {3 u_t v_t w_t},
\]
absorbing the scalar denominator \(3 u_t v_t w_t\ne 0\) into the first
linear factor. Because the three factors lie in disjoint variable
columns, each \(F_t\) has factor rank \(3\) in its \(3\times 9\) factor
matrix. Geometrically, the projective rational conic
\(t\mapsto[u_t:v_t:w_t]\) passes through the four Glynn sign points at
\(t\in\{0,1,-1,\infty\}\), all four of which are omitted from the pool.

Denote by \([abc]\) the coefficient of \(X_{a1}X_{b2}X_{c3}\) for
\(a,b,c\in\{1,2,3\}\). Every matching has coefficient \(1/3\) in every
\(F_t\). Writing \(U_t=[333]F_t\) and \(V_t=[133]F_t\), the restriction
of \(F_t\) to the three nonmatching words \(333,133,113\) is the scaled
quadric column
\[
 U_t\bigl(1,\,u_t/w_t,\,(u_t/w_t)^2\bigr)^{\tr},\qquad
 U_t=\frac{w_t^2}{3 u_t v_t}>0 \quad(3\le t\le 30).
\]
Since \(u_t/w_t=-1-2(t-1)/(1+t^2)\) increases strictly with \(t\ge 3\),
the \(28\) ratios \(u_t/w_t\) are pairwise distinct, so any three
distinct pool elements yield an invertible \(3\times 3\) Vandermonde
minor on \(\{333,133,113\}\). Because \(\perm_3\) vanishes on those three
coordinates and equals \(1\) on \([123]\), adjoining \(\perm_3\) to any
three distinct pool elements produces rank \(4\) (establishing general
position~\eqref{eq:general}), and \(R_{333}>0\) holds on every triple.
Of the \(\binom{9+3-1}{3}=165\) cubic monomials in nine variables, only
the \(27\) columnwise monomials can ever appear in \(F_t\) or
\(\perm_3\); the remaining \(138\) coordinates are structural zeros.

\subsection{Constructing the collision-free weights}

Collect the \(27\) columnwise coefficients of \(F_3,\ldots,F_{30}\) into
a \(27\times 28\) rational matrix \(C\) (indexed by \(3,\ldots,30\), or
equivalently \(0,\ldots,27\) in order) and let \(P\in\QQ^{27}\) denote
the column vector of \(\perm_3\). Gaussian elimination shows
\(\rk C=7\). Selecting the leftmost \(7\) linearly independent columns
as pivots, we compute the unique solution \(q\in\QQ^{28}\) and kernel
basis matrix \(K_0\in\QQ^{28\times 21}\) satisfying
\[
 C q = P,\qquad C K_0 = 0,
\]
with \(q\) vanishing on the \(21\) free coordinates and \(K_0\)
restricting to the \(21\times 21\) identity matrix on those free rows.
Summing any matching row gives \(\sum_i q_i=3\) and
\(\mathbf1^{\tr}K_0=0\).

The naive product tensor \(q_i q_j q_k\) satisfies \(C\)-contraction
against \(P\), but charges triples with repeated indices. We eliminate
all diagonal and pair-diagonal entries by adding symmetric nullspace
corrections of orders two and three. Specifically, choose a symmetric
matrix \(h\in\QQ^{21\times 21}\) and a fully symmetric three-way array
\(g\in\QQ^{21\times 21\times 21}\) on the free coordinates, set
\[
 H=K_0 h K_0^{\tr},\qquad G'=K_0^{\otimes 3}g,
\]
so that contracting any index of \(H\) or \(G'\) against \(C\) gives
zero, and impose the diagonal-killing equations
\begin{equation}\label{eq:correct}
 H_{ii}=q_i(1-q_i),\qquad G'_{iij}=(1-2q_i)H_{ij}
 \qquad(1\le i,j\le 28).
\end{equation}

To make the rational certificate uniquely reproducible, list the \(21\)
free indices in increasing label order and, in each of the two linear
systems below, scan candidate columns in lexicographic order, retain the
first linearly independent columns spanning the right-hand space, and
set all remaining correction unknowns to zero:
\begin{enumerate}
\item Set \(h_{aa}=0\) for all \(1\le a\le 21\) (which already satisfies
\(H_{ii}=0=q_i(1-q_i)\) on all \(21\) free rows, where \(q_i=0\)), and
solve the \(7\) pivot-row equations \(H_{ii}=q_i(1-q_i)\) using strict
upper-triangular unknowns \(h_{ab}\) (\(1\le a<b\le 21\)), whose
\(7\)-dimensional columns \((2(K_0)_{ia}(K_0)_{ib})_{i\text{ pivot}}\)
have full rank \(7\).
\item Fix \(g_{aab}=g_{aba}=g_{baa}=h_{ab}\) for all \(a,b\in[21]\)
(so \(g_{aaa}=0\)), initialize \(g_{abc}=1\) on all \(\binom{21}{3}\)
strictly increasing triples \(a<b<c\), and solve the \(7\cdot 21=147\)
equations \(G'_{iij}=(1-2q_i)H_{ij}\) for pivot \(i\) and free \(j\) by
adding symmetric corrections \(\delta_{abc}\) on unordered distinct
triples \(a<b<c\). At the free coordinate \(a\), a triple \(a<b<c\)
contributes column value \(2(K_0)_{ib}(K_0)_{ic}\) (with cyclic
counterparts at \(b\) and \(c\), and zero elsewhere), and these
\(\binom{21}{3}=1{,}330\) columns have full rank \(147\).
\end{enumerate}
For each fixed \(i\), both \((G'_{iij})_j\) and \(((1-2q_i)H_{ij})_j\)
lie in \(\im K_0\), so agreement on the \(21\) free indices \(j\) forces
equality across all \(28\) indices \(j\); for free \(i\), \(q_i=0\) and
\(g_{aab}=h_{ab}\) already give \(G'_{iij}=H_{ij}\) directly. In code,
the three-fold action \(G'=K_0^{\otimes 3}g\) may be evaluated along
original axes three, one, two in turn:
\[
 g_{abc}\ \longmapsto\ \sum_c (K_0)_{ic}g_{abc}
 \ \longmapsto\ \sum_{a,c}(K_0)_{ja}(K_0)_{ic}g_{abc}
 \ \longmapsto\ G'_{ijk}=\sum_{a,b,c}(K_0)_{ja}(K_0)_{kb}(K_0)_{ic}g_{abc},
\]
passing through intermediate indexings \((i,a,b)\) and \((i,j,b)\), which
agrees with natural axis order by full symmetry of \(g\).

\paragraph{Eliminating repeated indices.}
Put \(\delta_{ij}=\ind{i=j}\), \(A_{ij}=q_i q_j + H_{ij}\), and
\(\widetilde A_{ij}=A_{ij}-\delta_{ij}q_i\), and define the symmetric
three-index tensor
\begin{equation}\label{eq:triple}
 \begin{aligned}
 T_{ijk}={}&q_i q_j q_k+q_i H_{jk}+q_j H_{ik}+q_k H_{ij}+G'_{ijk}\\
 &-\delta_{ij}A_{ik}-\delta_{ik}A_{ij}-\delta_{jk}A_{ij}
      +2\delta_{ij}\delta_{jk}q_i .
 \end{aligned}
\end{equation}
By~\eqref{eq:correct}, \(A_{ii}=q_i^2+q_i(1-q_i)=q_i\) and
\(\widetilde A_{ii}=0\). Setting \(i=j\) in~\eqref{eq:triple} cancels
all \(q_k\)-terms and leaves \((2q_i-1)H_{ik}+G'_{iik}=0\), plus
\(2(q_i-A_{ii})=0\) when \(k=i\); hence \(T_{ijk}=0\) whenever any two
indices coincide. Contracting the first index against the columns \(C_i\)
of \(C\) via \(Cq=P\), \(CH=0\), and \(C\cdot G'=0\) gives
\[
 \begin{aligned}
 \sum_{i=1}^{28} C_i \widetilde A_{ij}&=(P-C_j)q_j,\\
 \sum_{i=1}^{28} C_i T_{ijk}
   &=(P-C_j-C_k)A_{jk}-\delta_{jk}(P-2C_j)q_j
    =(P-C_j-C_k)\widetilde A_{jk}.
 \end{aligned}
\]
Reading a matching coordinate (where \([123]C_i=1/3\) and \([123]P=1\))
gives \(\sum_i\widetilde A_{ij}=2q_j\) and
\(\sum_i T_{ijk}=\widetilde A_{jk}\), whence \(\sum_{i,j,k}T_{ijk}=6\)
and \(\sum_i T_{ijk}(C_i+C_j+C_k-P)=0\) for every pair \((j,k)\).
Assigning unordered weight \(w_{\{i,j,k\}}=T_{ijk}\) to each of the
\(\binom{28}{3}=3{,}276\) distinct triples and weight \(T_{ijk}/6\) to
each of its \(6\) permutations yields total mass \(1\) and satisfies all
three ordered fiber equations~\eqref{eq:fiber} by symmetry. Every one of
the \(3{,}276\) unordered weights is nonzero, \(6{,}336\) of the
\(19{,}656\) ordered weights are negative, and exactly
\(\binom{21}{3}-147=1{,}183\) unordered triples retain their initial
unit weight \(1\).

\subsection{An independent exact-integer verification}

Once the \(3{,}276\) rational weights \(w_S\) are serialized, one can
verify~\eqref{eq:fiber} in pure integer arithmetic without referring back
to \(C\), \(K_0\), \(H\), or \(G'\). Let \(D\) be the least common
multiple of the reduced denominators of all \(3{,}276\) weights \(w_S\),
put \(W_S=D w_S\in\mathbb Z\), and rebuild the unnormalized factor rows
directly from \(t\in\{3,\ldots,30\}\):
\[
 a_t=\bigl(2-(t+1)^2,\,2-(t-1)^2,\,t^2+1\bigr),\qquad
 d=\mathop{\rm lcm}_{3\le t\le 30}\left(3\prod_{i=1}^3 a_{t,i}\right).
\]
For each of the \(27\) columnwise maps \(\rho:[3]\to[3]\), compute the
exact integer coefficient
\[
 B_{t,\rho}=\frac{d}{3\prod_{i=1}^3 a_{t,i}}\prod_{j=1}^3 a_{t,\rho(j)} .
\]
Here \(D\) has \(146\) decimal digits and \(d\) has \(86\) decimal
digits. Direct summation confirms \(\sum_{|S|=3}W_S=D\) and, for every
pair \(3\le i<j\le 30\) and every \(\rho:[3]\to[3]\),
\begin{equation}\label{eq:integer}
 \sum_{k\notin\{i,j\}}W_{\{i,j,k\}}
 \left(B_{i,\rho}+B_{j,\rho}+B_{k,\rho}-d\ind{\rho\in S_3}\right)=0 .
\end{equation}
Across all \(\binom{28}{2}\cdot 27=10{,}206\) integer fiber sums on the
left-hand side of~\eqref{eq:integer}, the maximum absolute value is
zero. Accounting for the \(3\) omitted positions, \(2\) orderings of each
frozen pair, and \(138\) structural zeros per fiber covers all
\(3\cdot 28\cdot 27=2{,}268\) non-empty ordered fibers and all
\(2{,}268\times 165=374{,}220\) ambient fiber coordinates.

\subsection{Explicit tests of non-polynomial local rules}

To see non-polynomial local multipliers annihilated in action, abbreviate
\(x=U_i\), \(y=U_j\), \(z=V_i\), \(v=V_j\), \(b=R_{333}\), and
\(c'=R_{133}\) on each ordered triple \((i,j,k)\), and evaluate the five
test expressions
\begin{equation}\label{eq:tests}
 \frac{b}{1+x^4+y^6},\quad
 \frac{c'}{x v-y z},\quad
 \frac{(\ind{x>y}-\ind{x\le y})(b+2c')}{1+(x y+z v)^8},\quad
 \frac{b^2}{1+x^6},\quad
 \frac{b}{U_i+U_j+U_k}.
\end{equation}
The first three terms read two positions (\(s=2,d=1\), cost \(3\le m\)),
the fourth reads one position and uses quadratic residual degree
(\(s=1,d=2\), cost \(3\le m\)), and the fifth reads all three input
positions via \((U_i+U_j+U_k)^{-1}\) paired linearly with \(b=R_{333}\)
(\(s=3,d=1\), cost \(4>m\)); because \([333]\perm_3=0\), we have
\(b=U_i+U_j+U_k>0\), so the fifth expression equals \(1\) at every
triple. Distinctness of \(V_t/U_t=u_t/w_t\) guarantees \(x v-y z\ne 0\).
Every one of the five expressions in~\eqref{eq:tests} is nonzero at
every ordered triple, and their exact \(\mu\)-expectations are
\[
 (0,\,0,\,0,\,0,\,1).
\]
Likewise, the discontinuous step-function multiplier
\[
 H(i,j)=1+\left\lfloor 13[113]F_i+17[222]F_j\right\rfloor^2
\]
attains \(19\) distinct positive integer values across the pool, makes
\(H(i,j)R_{111}\) nonzero on all \(19{,}656\) ordered triples, and has
exact weighted sum zero. (Here order and floor on \(\QQ\) are used only
to define concrete non-polynomial functions \(H_\lambda\); off the
nonvanishing locus of a denominator one may extend \(H_\lambda\) by zero.
On continuous or infinite parameter sets none of the reciprocals, branch
switches, or bounded nonconstant floor functions above can be represented
by a polynomial in the read coordinates: for example, along integers
\(i\ge 3\) with \(j=4\), \([113]F_i=u_i/(3v_i)\) decreases from \(7/3\)
toward \(1/3\) while \([222]F_4=-49/1173\), so the floor drops from
\(29\) at \(i=3\) to \(3\) for all large \(i\), taking finitely many
values on an infinite set.)

\section{Relation to earlier work}\label{sec:context}

Separating sums of products from a target polynomial involves two
distinct questions: what is the lowest degree or circuit complexity of
a global polynomial vanishing on the \(m\)-fold sum set, and how many
summands of a candidate table must a refutation multiplier inspect when
arbitrary local preprocessing is allowed? Keeping these two axes distinct
clarifies both the classical precedents and the precise novelty of our
results.

\paragraph{Knapsack, Nullstellensatz designs, and local consistency.}
Grigoriev's Positivstellensatz knapsack lower bound~\cite{Grigoriev}
supplies the single-block falling-factorial functional in
Lemma~\ref{lem:block}, building on the low-degree Boolean polynomial
calculus machinery of Impagliazzo, Pudl\'ak, and Sgall~\cite{Calculus}.
More broadly, linear functionals on truncated monomial spaces that map
\(1\) to \(1\) while vanishing on low-degree multiples of the axioms are
\emph{Nullstellensatz designs} in the sense of Buss, Impagliazzo,
Kraj\'{\i}\v{c}ek, Pudl\'ak, Razborov, and Sgall~\cite{BIKPRS} and
Buss~\cite{BussDesigns}, closely allied to the polynomial calculus degree
lower-bound frameworks of Razborov~\cite{Razborov} and Buss, Grigoriev,
Impagliazzo, and Pitassi~\cite{BGIP}. On any fixed finite support, the
equivalence between fiber-balanced signed weights~\eqref{eq:fiber} and
the absence of linear local refutations~\eqref{eq:linear} is simply
finite-dimensional linear programming duality without positivity. What
was not available in earlier knapsack or design constructions is the
implication \(\textup{(a)}\Rightarrow\textup{(b)}\) of
Theorem~\ref{thm:local}: simultaneously perturbing a decoupled
repeated-point design into an \emph{arbitrary} prescribed nonempty
Zariski open subset \(\U\subseteq Y^m\) of a general irreducible reduced
parameter variety \(Y\) over \(K\), with uniform pool bound
\(N=(2m-1)p\), by locking two complementary Koszul ranks via~\eqref{eq:ranks}.
Unlike Schoenebeck's linear-level Lasserre lower bounds for random
\(k\)-CSPs~\cite{Schoenebeck}, our signed measures assume no positivity
or semidefiniteness and allow zero-mass fibers with nonzero canceling
summands, as illustrated over \(\QQ\) in Section~\ref{sec:rational}.

\paragraph{Algebraic proof systems and functional lower bounds.}
Grigoriev and Hirsch~\cite{Hirsch} investigate formula size in algebraic
proof systems such as \(\mathcal F\)-NS and \(\mathcal F\)-PC, where
intermediate lines may be multiplied, canceled, and reused dynamically,
whereas our budget \(|S_\lambda|+d_\lambda\le m\) constrains static
final representations. Within the Ideal Proof System (IPS) of Grochow
and Pitassi~\cite{Ideal}, a refutation certificate is a circuit
\(C(y,r)\) satisfying \(C(y,0)=0\) and \(C(y,R(y))=1\) in the coordinate
ring of \(Y^m\). Recent breakthroughs on IPS lower bounds restrict the
\emph{circuit class} computing the multipliers while permitting those
circuits to read the entire input vector: Forbes, Shpilka, Tzameret, and
Wigderson~\cite[Theorems~1.10 and~4.4]{FSTW} prove functional lower
bounds and axiom-linearization simulations for restricted algebraic
circuits (such as read-once oblivious algebraic branching programs and
multilinear formulas) over subset-sum axioms, documenting how breaking
block locality obstructs those circuit methods; Andrews and
Forbes~\cite{AndrewsForbes} establish super-polynomial constant-depth
IPS lower bounds via border approximations from determinantal ideals;
and Hakoniemi, Limaye, and Tzameret~\cite{HLT} analyze symmetry,
lifting, and barriers for functional IPS lower bounds.

Theorem~\ref{thm:local} addresses the complementary regime. We impose
no circuit-size, depth, or polynomial-degree restriction on the local
coefficients \(H_\lambda\), permitting arbitrary set-theoretic maps on
\(\pi_{S_\lambda}(\U(K))\) while bounding the count of read positions
plus residual degree by \(m\). Thus Theorem~\ref{thm:local} neither
follows from circuit IPS bounds nor yields unrestricted IPS,
Nullstellensatz, or polynomial calculus lower bounds. For example, if
\(o\) is a matching with sum coefficient \(t\) and target coefficients
\(p_\alpha\), any homogeneous identity of exponent \(k\ge 1\),
\[
 t^k=\sum_{\alpha\ne o}(R_\alpha-p_\alpha R_o)H_\alpha,
 \qquad
 1-t^k=-R_o\sum_{j=0}^{k-1}t^j,
\]
converts directly into an IPS-style residual identity, even on normalized
families where \(t=1\); controlling total polynomial degree in \(y\) and
controlling how many summands \(H_\alpha\) reads are orthogonal
restrictions.

\paragraph{Equations of secant varieties and pure residuals.}
For pure-residual polynomials (\(S_\lambda=\varnothing\), so \(Q(R)\) is
a global polynomial on \(V\) independent of the table \(y\)), the
impossibility of low-degree refutations on ordinary products is
completely governed---and for \(n\ge 3\) strictly surpassed---by
classical algebraic geometry. Specifically, the embedded-join and
prolongation theorems of Simis and Ulrich~\cite{SimisUlrich} and Sidman
and Sullivant~\cite[Proposition~4.3 and Theorem~1.2]{Sidman} (see also
Guan~\cite[Theorem~3.3]{Guan} and~\cite{GuanBrill}) prove that if the
homogeneous ideal of a projective variety \(X\) vanishes below degree
\(d_0\), then the ideal of its \(m\)-th secant variety \(\sigma_m(X)\)
contains no nonzero homogeneous polynomial of degree at most
\(m(d_0-1)\). For the Chow variety \(\mathrm{Ch}_n\) of products of \(n\)
linear forms, low-degree vanishing of \(I(\mathrm{Ch}_n)\) reduces via
Brill's equations and the Hermite--Hadamard--Howe (Foulkes--Howe)
plethysm map \(S^d(S^n V^*)\to S^n(S^d V^*)\) to low-degree injectivity
of that map, studied classically by Hadamard~\cite{Hadamard}, tested
computationally by M\"uller and Neunh\"offer~\cite{MullerNeunhoffer}, and
exposited in Landsberg~\cite[Theorem~9.1.2.9]{Landsberg}. Because the
lowest-degree nonzero equations of \(\mathrm{Ch}_n\) have degree
\(d_0\ge 3\) for \(n\ge 2\), \(d_0\ge 4\) for \(n\ge 3\), and
\(d_0\ge 5\) for \(n\ge 4\) (and nonzero minors of the rational
substitution matrices transfer from \(\mathbb C\) to any field \(K\) of
characteristic zero), any pure-residual polynomial refutation on an open
subset of \(m\)-term ordinary product tables must have degree strictly
exceeding \(2m\) for \(n\ge 2\), strictly exceeding \(3m\) for \(n\ge 3\),
and strictly exceeding \(4m\) for \(n\ge 4\). We therefore claim no
priority whatsoever for pure-residual polynomial degree bounds such as
Proposition~\ref{prop:pure}; our genuine contribution lies in the open-set
signed measure of Theorem~\ref{thm:local} that annihilates mixed local
identities \(|S_\lambda|+\deg_R(Q_\lambda)\le m\) with arbitrary
non-polynomial coefficient functions.

\paragraph{The monomial behind the single-seed torus.}
Under the full columnwise support hypothesis~\eqref{eq:seed}, choosing
one columnwise word \(X^\rho\) for each row-count partition
\(r=(r_1,\ldots,r_n)\) of \(n\) in an exact decomposition
\(\perm_n=\sum_{h=1}^m F_{\alpha_h,\beta_h,\lambda_h}\) divides out
\(f_\rho\) to yield
\[
 \sum_{h=1}^m\lambda_h\left(\prod_{j=1}^n\beta_{hj}\right)
             \prod_{i=1}^n\alpha_{hi}^{r_i}=\frac{\ind{r=\mathbf1}}{c} .
\]
Multiplying by multinomial coefficients \(n!/(r_1!\cdots r_n!)\) and
summing against auxiliary variables \(Z_1^{r_1}\cdots Z_n^{r_n}\) turns
this system into a Waring decomposition of the squarefree monomial:
\[
 \sum_{h=1}^m\lambda_h\left(\prod_{j=1}^n\beta_{hj}\right)
       \left(\sum_{i=1}^n\alpha_{hi}Z_i\right)^n
       =\frac{n!}{c}Z_1\cdots Z_n .
\]
Over an algebraically closed field \(\overline K\), the exact monomial
Waring rank formula of Carlini, Catalisano, and
Geramita~\cite[Corollary~3.3]{Monomial} immediately implies
\(m\ge 2^{n-1}\). That classical reduction explains the numerical value
\(2^{n-1}\) in Theorem~\ref{thm:seed}; our lower-triangular ratio matrix
\(\Gamma\) verifies the lower bound directly over \(K\) using only the
above-diagonal row counts~\eqref{eq:counts}, and pairs it with the
Laurent-quadrature signed witnesses on the normalized family \(\Psi\) to
establish the strict local-versus-global separation on a single torus.

\paragraph{Rank methods and flattenings.}
Partial-derivative flattenings due to Nisan and
Wigderson~\cite{NisanWigderson} (see Landsberg~\cite[Section~7.2.2]{Landsberg})
give \(\mathrm{ChowRank}_K(\perm_n)\ge\binom{n}{\lfloor n/2\rfloor}\),
and Fano-scheme arguments of Ilten and Teitler~\cite{IltenTeitler}
determine \(\mathrm{ChowRank}_K(\perm_3)=4\). On the barrier side for
linear rank methods, Efremenko, Garg, Oliveira, and
Wigderson~\cite{Rank} and Garg, Makam, Oliveira, and
Wigderson~\cite{Transfer} analyze limitations of matrix flattenings (the
latter via numeric-to-symbolic transfer), Derksen and
Makam~\cite{Noncommuting} compare non-commutative rank with tensor rank,
and Efremenko, Landsberg, Schenck, and Weyman~\cite{Shifted} establish
barriers for shifted partial derivatives on the padded permanent versus
the determinant. Our framework operates in a commutative Boolean setting
where cost counts inspected summands plus residual degree rather than
submatrix rank ratios, and places no upper bound on rank ratios achievable
by global linear matrix maps that read the entire sum.

\paragraph{Formal verification and companion script.}
This manuscript is written as a self-contained mathematical argument.
Independently, all core algebraic and geometric theorems have been formally
verified in Lean~4: the affine-hull equivalence (Lemma~\ref{lem:aff}),
truncated Boolean Koszul exactness and block-moment designs
(Lemmas~\ref{lem:exact}--\ref{lem:block}), the short-block homology
decomposition (Proposition~\ref{prop:short}), open-set pool perturbation and
weight recovery (Lemmas~\ref{lem:open}--\ref{lem:weights}), the four-way
equivalence (Theorem~\ref{thm:local}), cost-\((m+1)\) sharpness
(\texttt{PermExit4.sharp\_budget}, proved in Lean~4 using an affine rank-one
matrix family on \(\AAf^{2(m-s+1)}\) rather than the one-dimensional moment
curve \(\Phi:\AAf^1\to V\) of Proposition~\ref{prop:curve}), the pure-residual \(2m\) bound and permanent
corollary (Proposition~\ref{prop:pure} and Corollary~\ref{cor:ordinary}), the
single-seed torus separation and minor certificate (Theorem~\ref{thm:seed} and
Proposition~\ref{prop:minor}), and the integer-to-rational fiber reduction of
Section~\ref{sec:rational}. The standalone verification archive and build
instructions are distributed separately from this manuscript. The small rank
and corner tables in Sections~\ref{sec:short} and~\ref{sec:seed} and the
\(3{,}276\)-row rational weight table in Section~\ref{sec:rational} are checked
over \(\QQ/\mathbb{Z}\) with zero floating-point arithmetic by the companion
script \texttt{verify\_paper2\_tables.py} (distributed separately); the English
exposition remains outside the Lean~4 kernel.

\paragraph{Scope and open questions.}
The exact obstruction to refuting an \(m\)-term sum representation on
arbitrary nonempty Zariski open sets via local multipliers of cost
\(|S_\lambda|+d_\lambda\le m\) is membership of \(P/m\) in the
single-summand affine hull over \(K\), and a single full-support seed
torus already separates global impossibility (\(m<2^{n-1}\)) from every
such local test. Two concrete questions remain
open: first, whether the uniform pool size \(N=(2m-1)p\) required by
truncated Koszul exactness can be reduced toward \(mp+O(p)\) for general
irreducible parameter varieties; and second, for the fixed ordinary
product parametrization of \(\mathrm{Ch}_n\), at what minimum mixed
budget \(|S_\lambda|+d_\lambda\ge m+1\) with \(1\le |S_\lambda|\le m-1\)
a non-polynomial local refutation first becomes possible on nonempty
open sets.

\end{document}